\documentclass[11pt,reqno,a4paper]{amsart}

\usepackage[margin=28mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfgentounicode
  \IfFileExists{pdftex/glyphtounicode.tex}
    {\input{pdftex/glyphtounicode.tex}}
    {\input{glyphtounicode}}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{tealink}{RGB}{17,108,105}
\usepackage[colorlinks=true,linkcolor=tealink,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={Irrational powers and the finiteness of central configurations},
  pdfauthor={Kefeng Liu and Yangshanshan Liu},
  pdfsubject={Central configurations and simultaneous limits}
}

\makeatletter
\@ifundefined{subjclassname@2020}{%
  \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}%
}{}
\makeatother
\newtheorem*{theorem*}{Theorem (Simultaneous limits)}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathcal{F}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\diag}{diag}

\title[Irrational powers and central configurations]{Irrational powers and the finiteness\\
  of central configurations}
\author{Kefeng Liu}
\address[Kefeng Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{kefengliu@cqut.edu.cn}
\author{Yangshanshan Liu}
\address[Yangshanshan Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{lyss6133@126.com}
\date{\today}

\begin{document}

\begin{abstract}
Let $S$ be a $C^1$ semialgebraic manifold and let $g,f_1,\ldots,f_n$ be $C^1$ semialgebraic functions on $S$, with $f_i>0$. For positive constants $a_i$ and any irrational $\beta$, the tuple $(f_1,\ldots,f_n)$ takes only finitely many values at the critical points of $g+\sum_i a_i f_i^\beta$. For the potential $\sum_{i<j}m_i m_j r_{ij}^{-\alpha}$ this gives finiteness of central configurations up to similarity at every irrational $\alpha>0$. For each $N$, a single bound holds for all positive masses, all Euclidean dimensions and all $\alpha>0$ outside a finite set of rational exponents.

Let $\alpha=\alpha_0+h$ with $0\ne h\to0$ and $\alpha_0>0$. For exact central configurations, fixing the first-order mass variation $m'=m+hv+o(|h|)$ leaves only finitely many limiting shapes, even when each target chooses its own remainder. At rational $\alpha_0$ we allow arbitrary rates of mass variation and require all entries of a tuple to share the same masses and exponent at each step. The set of limit tuples has dimension at most $N-1-b_m$, independently of tuple length, where $b_m=\operatorname{trdeg}_{\mathbb{Q}}\mathbb{Q}(m_i/\sum_j m_j:1\le i\le N)$. Both conclusions hold when the position gradient of the scale-invariant potential is $o(|h|)$ at fixed scale. We do not claim that every limit satisfying this residual condition is attained by exact central configurations. Finiteness of the full Newtonian fibre remains open in general.
\end{abstract}
\maketitle

\section{Introduction and main results}

Consider the motion of $N\ge2$ bodies of positive masses $m_1,\ldots,m_N$ in $\R^D$, $D\ge1$. Write $q_i$ for the position of the $i$th body and $r_{ij}=|q_i-q_j|$ for the mutual distances. For $\alpha>0$ the equations of the homogeneous $N$-body problem are
\[
  m_i\ddot q_i=\nabla_{q_i}U_{\alpha,m}(q),\qquad
  U_{\alpha,m}(q)=\sum_{i<j}\frac{m_i m_j}{r_{ij}^{\alpha}} .
\]
The case $\alpha=1$ gives Newtonian gravitation. The force on body $i$ due to body $j$ is $\alpha m_i m_j(q_j-q_i)r_{ij}^{-A}$, where $A=\alpha+2$ as in Hampton~\cite{Ham19}. Its magnitude is proportional to $r_{ij}^{-(\alpha+1)}$.

Let $c_m=m_{\rm tot}^{-1}\sum_i m_iq_i$ be the centre of mass, where $m_{\rm tot}=\sum_i m_i$. A collision-free configuration is \emph{central} if $\ddot q_i=-\alpha\lambda(q_i-c_m)$ for all $i$ with the same $\lambda>0$. Equivalently,
\begin{equation}\label{eq:central}
  \sum_{j\ne i}m_j(q_i-q_j)r_{ij}^{-\alpha-2}=\lambda(q_i-c_m),
  \qquad 1\le i\le N .
\end{equation}
In the centre-of-mass frame, a central configuration $q$ generates a homothetic solution $\rho(t)q$ with $\rho>0$ and $\ddot\rho=-\alpha\lambda\rho^{-\alpha-1}$. In the plane, rotating $q$ at angular speed $\sqrt{\alpha\lambda}$ gives a relative equilibrium.

For fixed masses and exponent, are there only finitely many central configurations up to similarity? We keep the labels fixed and allow translations, orthogonal transformations (including reflections) and positive dilations. For $D=2$ and $\alpha=1$ this is Smale's sixth problem~\cite{Sma98}. We ask how the answer depends on $\alpha$.

\begin{theorem}\label{thm:irrational}
For every irrational $\alpha>0$, every $N\ge 2$, every $D\ge 1$ and every choice of positive masses, the number of central configurations up to similarity is finite.
\end{theorem}

The proof uses a general result on constrained critical points (Theorem~\ref{thm:critical}). Once the scale is fixed, it controls the individual distances as well as the value of the potential.

Normalize by $c_m=0$ and $I_m=1$, where $I_m=\sum_i m_i|q_i-c_m|^2$ is the moment of inertia. We omit the mass subscript on $U$ and $I$ when the masses are fixed. The normalized distance tuple $x(q)=(r_{ij})_{i<j}$ determines the \emph{shape}, since the Gram matrix of the vectors $q_i-q_1$ has entries $(r_{1i}^2+r_{1j}^2-r_{ij}^2)/2$. Let $X_{\alpha,m}^{D}$ denote the set of central shapes in $\R^D$.

\begin{corollary}\label{cor:uniform}
For each $N$ the set
\[
 E_N=\{\alpha>0:\ X_{\alpha,m}^{N-1}\text{ is infinite for some }
                       m\in\R_{>0}^N\}
\]
is a finite subset of $\Q_{>0}$. There is an integer $B_N$ such that $\# X_{\alpha,m}^{D}\le B_N$ for every $\alpha>0$ outside $E_N$, every positive mass vector and every $D$.
\end{corollary}

The exceptional set $E_N$ is definable in the real exponential field. By o-minimality it is a finite union of points and intervals. Theorem~\ref{thm:irrational} rules out every nontrivial interval. Since $N$ points span at most $N-1$ dimensions, $1\in E_N$ would mean that some positive masses admit infinitely many Newtonian shapes in some dimension, possibly higher than two. We leave this question open for general $N$.

\subsection*{From critical values to mutual distances}
Normalized central configurations are critical points of $U_\alpha$ on the collision-free part of the ellipsoid $c_m=0$, $I_m=1$. The critical locus has finitely many definably connected components, on each of which $U_\alpha$ is constant. Knowing the value of the sum does not in general determine its summands. We apply the following theorem with $f_{ij}=r_{ij}$, $a_{ij}=m_i m_j$, $g=0$ and $\beta=-\alpha$.

\begin{theorem}\label{thm:critical}
Let $S$ be a $C^1$ semialgebraic submanifold of a real Euclidean space. Let $f_1,\ldots,f_n$ be positive $C^1$ semialgebraic functions on $S$, and let $g:S\to\R$ be any $C^1$ semialgebraic function. Fix positive $a_1,\ldots,a_n$ and $\beta\in\R\setminus\Q$. At critical points on~$S$~of
\[
  g+\sum_{i=1}^n a_i f_i^\beta
\]
the tuple $(f_1,\ldots,f_n)$ takes only finitely many values.
\end{theorem}

No assertion about the number of points in a single fibre of the tuple is intended. For rational powers the statement can fail. For example, $x^{-1}+y^{-1}$ is constant on the arc $x>1,\ y=x/(x-1)$. For irrational powers it can also fail if the coefficients have opposite signs, as one sees from $x^\beta-y^\beta$ on the positive diagonal.

\subsection*{Limits at a prescribed exponent}
For any $\alpha_0>0$, Corollary~\ref{cor:uniform} bounds the number of central shapes by $B_N$ in a small punctured neighbourhood of $\alpha_0$. Which shapes at $\alpha_0$ can arise as limits?

Write $\alpha=\alpha_0+h$, $0\ne h\to0$, and normalize with the limiting masses $m$. Along one prescribed definable path $m'(h)\to m$, there are at most $B_N$ branches of central shapes on each side of zero, each with at most one limit. Theorem~\ref{thm:limits} prescribes only the first-order data $m'=m+hv+o(|h|)$. Even if each target chooses its own sequence and remainder, the number of limit shapes for fixed $m,v,\alpha_0$ is bounded in terms of $N$ alone. Here the targets are limits of exact solutions. On the fixed normalization the same conclusion holds if the position gradient of $I_{m'}^{\alpha/2}U_{\alpha,m'}$ is $o(|h|)$. Thus only finitely many Newtonian shapes at $m$ can arise with $m'-m=o(|\alpha-1|)$. A family confined to $\alpha=1$ remains possible.

\subsection*{Simultaneous limits}
Can two given shapes be approached using the same masses and exponents at every step? Fix a rational $\alpha_0>0$. Allow $M\to m$ at any rate, normalizing both mass vectors to have sum one. Let $\mathcal A_s(m)$ consist of ordered $s$-tuples of shapes, with repetitions allowed, attainable along a common sequence $(M,\alpha_0+h)$. Each tuple may choose its own sequence. Our results do not imply that every central shape belongs to $\mathcal A_1(m)$ or that individual attainability implies joint attainability. We allow exact and approximate solutions. For each entry the positions must tend to a collision-free representative normalized with $m$, and the full position gradient of $F=I_M^{\alpha/2}U_{\alpha,M}$ must have norm $o(|h|)$ (see \eqref{eq:simultaneous}).

\begin{theorem*}
For each positive rational $\alpha_0$ there is a finite semialgebraic stratification of the mass simplex over the real algebraic numbers, valid simultaneously for all dimensions and tuple lengths. If $m$ lies in a stratum of codimension $c$, then
\[
  \dim\mathcal A_s(m)\le c\le N-1-b_m
  \qquad(s\ge1),\qquad
  b_m=\trdeg_\Q\Q(m_1,\ldots,m_N).
\]
\end{theorem*}
This is the dimension assertion of Theorem~\ref{thm:simultaneous}. On each open mass stratum furnished by that theorem even $\mathcal A_1(m)$ is finite. From $L$ distinct central shapes at $(m,\alpha_0)$ one can form at most $C_N L^c$ attainable ordered $s$-tuples for $1\le s\le N$, with $C_N$ depending only on $N$. If $L>C_N$, some subset of at most $c+1$ shapes cannot be approached simultaneously (Corollary~\ref{cor:samples}). Consequently a single attainable tuple has at most $C_N$ distinct entries, regardless of its length.

For exact solutions, the graph of normalized distance tuples over $(M,h)$ has finite fibres for small $|h|>0$. Its dimension is at most $N$, so its frontier at $h=0$ has dimension at most $N-1$. This frontier argument applies only to exact solutions. To treat the residuals in \eqref{eq:simultaneous} we compare two ranks on the same algebraic tangent space, using the common mass sequence for the upper bound and the logarithms of the distances for the lower bound.

\subsection*{Related work}
In the planar Newtonian problem, Hampton and Moeckel~\cite[Thm.~1]{HM06} proved finiteness for four bodies and Albouy and Kaloshin~\cite[Thm.~2]{AK12} for five bodies outside an algebraic set of codimension two in mass space. Recent preprints report finiteness for all positive masses with five bodies \cite{Tom26a} and six bodies~\cite[Thm.~1.1]{Tom26b}, and for generic masses with arbitrary $N$~\cite{Aqu26,Cha26,LL26b}. For the five-body case see also \cite{LL26a}, whose use of the distance products in \cite{AK12} requires a separate check of Diagram~9. None of these preprint results enters our proofs. Aquino-Michaels~\cite[Problem~12.2]{Aqu26} asks for which $A>2$ his method yields generic finiteness. Our approach leaves the range of that method open.

Nurowski~\cite[Problem~1.1]{Nur26} asks about generic finiteness for fixed homogeneity $\sigma$ and affine dimension. For $\sigma=-\alpha<0$ with $\alpha\notin E_N$, Corollary~\ref{cor:uniform} covers all positive masses in every affine dimension. For $\sigma=2k$, $k\ge2$ integral, two regular $(k+1)$-gons with equal masses on the same circle give a continuous family as the relative angle varies away from collisions~\cite[Thm.~1.10]{Nur26}.

In the Dziobek case (affine dimension $N-2$, $N\ge4$), Dias~\cite[Thm.~6.8]{Dia17} proved generic finiteness for fixed exponents including all positive integers $\alpha$ (his $a=-(\alpha+2)/2$). His later work~\cite[Thms.~5.11 and~5.13]{Dia26} treats a family of homogeneous pair potentials with real exponents in this case. On a line, each ordering determines one configuration up to translation and positive scaling. The exponent of the force magnitude in \cite[Thm.~1.5]{WX09} is $\alpha+1$ in our notation. See also \cite[Thm.~6]{Ham19}. For four equal planar masses the classification gives four types up to similarity and relabelling, by Hampton~\cite[\S3.2]{Ham19} for $A>3$ and Huangfu and Shen~\cite[Thm.~1.1]{HS26} for $2<A\le3$. Exactly one type has a single reflection axis~\cite[Cors.~1.2 and~5.5]{HS26}, answering Albouy, Cabral and Santos~\cite[Problem~11]{ACS12} with $a=-A/2$.

\subsection*{Ideas of the proofs}
Along a germ $z(t)$ of critical points in Theorem~\ref{thm:critical}, let $x_i=f_i(z(t))$ and $y_i=x_i^\beta$. The power rule gives $\dot y_i/y_i=\beta\dot x_i/x_i$, yet the closed algebraic forms $d\log y_i-\beta\,d\log x_i$ may be nonzero over $\C(x,y)$. Their rank gives a lower bound on the transcendence degree. Criticality and a positive definite pairing give an upper bound. Two specializations of a matrix over $\Q[t]$ make these bounds incompatible for a varying tuple, even for algebraic irrational $\beta$ (Proposition~\ref{prop:dimensions} and Section~\ref{sec:identity}).

For rational exponents the power rule holds algebraically as well. Varying the exponent introduces logarithms, since $\partial_\alpha r^{-\alpha}=-r^{-\alpha}\log r$. Sections~\ref{sec:log} and~\ref{sec:limits} combine logarithmic differentials with specialization for fixed first-order mass data. In Section~\ref{sec:simultaneous} we compare two rank bounds on the same algebraic tangent space. The logarithms of the distances give the lower bound (Lemma~\ref{lem:logrank}) and the shared masses give the upper bound (Lemma~\ref{lem:upperrank}). The proof is independent of the product theorem and Hessian assumptions in the subsequent analysis of mass derivatives and arcs (Sections~\ref{sec:varying}--\ref{sec:arcs}).

\subsection*{Deductions and applications}

\begin{proof}[Deduction of Theorem~\ref{thm:irrational}]
Taking scalar products with $m_iq_i$ in \eqref{eq:central} and summing gives $\lambda I=U_\alpha$. Since $\nabla U_\alpha=-(\alpha\lambda/2)\nabla I$, each normalized central configuration is critical on the collision-free part of the ellipsoid $c_m=0$, $I=1$. This is a smooth semialgebraic manifold. Theorem~\ref{thm:critical} gives finitely many distance tuples, hence finitely many shapes.
\end{proof}

\begin{corollary}\label{cor:perturbation}
On the collision-free part of the normalized space $c_m=0$, $I=1$, let $g$ be any $C^1$ semialgebraic function of the positions. For irrational $\alpha>0$ and $\epsilon\ne 0$, the critical points of
\[
  g+\epsilon U_\alpha
\]
give only finitely many distance tuples. In particular $g$ may be the Newtonian potential.
\end{corollary}

\begin{proof}
Divide by $\epsilon$ and use Theorem~\ref{thm:critical}. The scale is fixed in this assertion since the two terms can have different degrees of homogeneity.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:uniform}]
Every configuration spans an affine space of dimension at most $N-1$. An isometry of this span preserves the central equations \eqref{eq:central}. It thus suffices to use $D=N-1$. The family of distance sets is definable in the real exponential field since $r^{-\alpha}=\exp(-\alpha\log r)$. A fibre is infinite precisely when some coordinate projection contains an interval. This is a definable condition on $(\alpha,m)$. Its projection $E_N$ to the exponent axis contains no irrational number by Theorem~\ref{thm:irrational}. By o-minimality~\cite{Wil96,Dri98}, $E_N$ is a finite union of points and intervals, hence finite. Cell decomposition over the parameter space bounds the cardinalities of all finite fibres.
\end{proof}

\subsection*{Isolated shapes and exceptional exponents}
A persistent shape can still become degenerate. The regular heptagon of equal masses acquires an extra zero mode at $A=4$~\cite[Lemma~2]{Ham19}. Natrup, Wang and Wang \cite[Thm.~2.1]{NWW25} state a uniform bound for nondegenerate planar configurations. We can choose $B_N$ to cover all finite fibres, including those at exponents in $E_N$, and all isolated shapes in any fibre. For the latter assertion use the definable condition that some ball about the given point contains no other point of the same fibre. The isolated points form a definable discrete set in each fibre, hence a finite set. Apply cell decomposition for each $1\le D\le N-1$ and take the largest bound. This last step accounts for a shape isolated in a smaller dimension that might fail to be isolated in a larger one. Nondegeneracy modulo the symmetries implies isolation. This argument gives no numerical bound.

The set $E_N$ is the smallest exceptional set that works simultaneously for all positive masses and dimensions. In particular, planar finiteness at $\alpha=1$ covers precisely the shapes of affine dimension at most two. To exclude $1$ from $E_N$ one must also account for the remaining dimensions. For instance, for $N=4$ the only additional case is a simplex. Affine independence in \eqref{eq:central} gives $r_{ij}^{-3}=\lambda/m_{\rm tot}$ for each pair, so this simplex is regular. Corollary~\ref{cor:uniform} gives no effective list of the elements of $E_N$. Nevertheless, the pairs $(\alpha,m)$ for which $X_{\alpha,m}^{N-1}$ is infinite form a semialgebraic set over $\Q$. Indeed, it suffices to take the finite union over $\alpha\in E_N$. At each such rational exponent, adjoining positive roots makes the equations semialgebraic over $\Q$, and the interval test in the proof of Corollary~\ref{cor:uniform} is a real closed field formula. Thus if a given exponent admits an infinite fibre at all, it admits one at positive real algebraic masses, by transfer to the real algebraic numbers. They can be normalized to sum one. This argument does not imply the existence of rational masses with that property.

\subsection*{Two applications}
On $(S^{D-1})^N$ with the diagonals removed, take $f_{ij}=|q_i-q_j|$. For arbitrary $C^1$ semialgebraic $g$, positive weights and a common irrational power, the constrained critical points in Theorem~\ref{thm:critical} represent finitely many orthogonal congruence classes, since $\langle q_i,q_j\rangle=1-r_{ij}^2/2$. If $g$ lacks rotation invariance, an orbit containing a critical point need not consist of critical points.

\begin{corollary}\label{cor:pentagon}
For five fixed positive masses in the plane and every real force exponent $A\ge2$, there are only finitely many central shapes satisfying $r_{12}=r_{23}=r_{34}=r_{45}=r_{51}$. At $A=2$ we use the force law in \eqref{eq:central} with $r_{ij}^{-2}$, corresponding to the logarithmic potential.
\end{corollary}

\begin{proof}
Deng and Hampton~\cite[Thm.~1]{DH23} cover rational $A\ge2$, including the endpoint, for nonzero masses with nonzero subset sums. Positive masses meet these hypotheses. For irrational $A$ apply Theorem~\ref{thm:irrational} with $\alpha=A-2$. This answers the conjecture following their theorem for positive masses.
\end{proof}

\section{Logarithmic differentials}

We distinguish two operations. A dot is differentiation along a one-parameter family. The letter $d$ denotes the universal differential over the constant field $\C$. The latter remembers all algebraic tangent directions, including directions which are not obtained by differentiating the given family.

Unless specified otherwise, definability is in the real exponential field, with real parameters allowed. We use o-minimality \cite{Wil96}, definable choice, one-variable monotonicity, $C^1$ cell decomposition and the dimension formula for definable maps \cite{Dri98}. Decomposing with parameters first bounds the sizes of the finite fibres uniformly. Fibrewise closure is definable by the usual ball criterion with the base parameters fixed.

Let $\F$ be the complexification of the field of real definable germs at $0^+$. By o-minimality a nonzero germ is eventually nonzero. Every germ is eventually $C^1$, with definable derivative. Differentiation therefore defines a derivation. Its real constants are precisely the constant germs by the mean value theorem. Adjoining $\mathrm{i}$ gives the field of constants $\C$.

For a finitely generated subfield $K/\C$ of $\F$ write $\Omega_K=\Omega^1_{K/\C}$ and $d\log f=df/f$ for $f\in K^*$. Differentiation need not preserve $K$. It gives a $K$-linear map
\[
  \partial:\Omega_K\longrightarrow\F,\qquad df\longmapsto\dot f.
\]

\begin{lemma}\label{lem:residues}
Let $K$ be any finitely generated field extension of $\C$. For $f=(f_1,\ldots,f_m)\in(K^*)^m$, let $H_f\subset\R^m$ be the orthogonal complement of the integral vectors $u$ for which $f^u$ is constant. The constant linear relations among $d\log f_1,\ldots,d\log f_m$ form the complex span of these integral relations.
\end{lemma}

\begin{proof}
Take a normal projective model of $K$ over $\C$. For each prime divisor $T$ form the row $(\ord_T f_i)_i$. Only finitely many rows are nonzero. The integral kernel gives exactly the constant products. Indeed a rational function with zero divisor on a normal projective variety is constant. If $\sum c_i\,d\log f_i=0$ with $c_i\in\C$, the logarithmic residue along every $T$ gives $\sum c_i\ord_T f_i=0$. This follows locally by writing $f_i=t^{k_i}v_i$ with $v_i$ a unit at a general smooth point of $T$. The kernel of an integer matrix over $\C$ is spanned by its integer kernel. The converse follows by logarithmic differentiation.
\end{proof}

\begin{lemma}\label{lem:closed}
Let $\omega_1,\ldots,\omega_n\in\Omega_K$ be closed one-forms with $\partial\omega_i=0$. Every $K$-linear relation among them is generated by constant relations.
\end{lemma}

\begin{proof}
Choose a maximal $K$-independent sublist $\theta_1,\ldots,\theta_b$. Write any remaining form as $\omega=\sum h_j\theta_j$. Taking the exterior derivative gives $\sum dh_j\wedge\theta_j=0$. Contract with $\partial$ after extending scalars to $\F$. Since $\partial\theta_j=0$, we obtain
\[
  \sum_j\dot h_j\,\theta_j=0\quad\text{in }\Omega_K\otimes_K\F.
\]
Independence is preserved by scalar extension. Hence every $\dot h_j=0$, as required.
\end{proof}

The use of closed one-forms here is related to the differential algebra argument of Ax~\cite{Ax71}. For comparison, Bays, Kirby and Wilkie~\cite[Thm.~1.1 in the preprint]{BKW10} bound the transcendence degree of positive real numbers and their powers under multiplicative independence and exponential transcendence of the exponent. Our argument concerns functions along a germ. It uses closedness and positive weights and allows algebraic irrational exponents. No transcendence conjecture is needed.

\section{Two dimension bounds}

Let $x_1,\ldots,x_n$ be positive real definable germs. Write $y_i=x_i^\beta$ and $K=\C(x,y)$.

\begin{proposition}\label{prop:dimensions}
\postdisplaypenalty=10000
Suppose $\beta$ is irrational, $a_i>0$, and
\begin{equation}\label{eq:closed}
  \eta=\sum_i a_i y_i\,d\log x_i,\qquad
  d\eta=0\quad\text{in }\bigwedge^2\Omega_K.
\end{equation}
Then every $x_i$ is constant.
\end{proposition}

Closedness is required for algebraic differentials. Merely testing $\eta$ on the derivative along the path would give no such information.

\begin{proof}
Suppose some $x_i$ varies. Put $V=H_x=H_y$ and $H=H_{(x,y)}$ in the notation of Lemma~\ref{lem:residues}. The equality $H_x=H_y$ holds because $(x^u)^\beta=y^u$ on the positive germ. Both projections $H\to V$ are onto, as is seen from the divisor rows in that lemma. Write
\[
  s=\dim H,\qquad B=\{v-\beta u:(u,v)\in H\}\subset V,
  \qquad b=\dim B.
\]

\emph{The irrationality estimate.} For $t\in\C$ let $L_t:H_\C\to\C^n$ take $(u,v)$ to $v-tu$. In a rational basis of $H$ all minors belong to $\Q[t]$. If $\beta$ is algebraic irrational, choose any other conjugate $\beta'$, possibly nonreal. If $\beta$ is transcendental, choose any other transcendental number $\beta'$. In either case exactly the same minors vanish at the two parameters. Both maps have rank $b$, and $(L_\beta,L_{\beta'})$ is injective, so
\begin{equation}\label{eq:irrationality}
  s\le 2b.
\end{equation}
No independence between $\beta$ and the weights is assumed.

\emph{The lower bound.} Set $d_K=\dim_K\Omega_K=\trdeg_\C K$ and
\[
  \omega_i=d\log y_i-\beta\,d\log x_i.
\]
These forms are closed and are killed by $\partial$. By Lemma~\ref{lem:residues} their constant relations form $B_\C^\perp$ in $\C^n$. By Lemma~\ref{lem:closed} they span a space of dimension $b$ over $K$. The nonzero derivative along the germ kills this space, so
\begin{equation}\label{eq:lower}
  d_K\ge b+1.
\end{equation}

\emph{The upper bound.} By \eqref{eq:closed} and $dy_i\wedge d\log y_i=0$, we find
\[
  \sum_i a_i\,dy_i\wedge\omega_i=-\beta\,d\eta=0.
\]
Contraction with $\partial$ gives $\sum_i a_i\dot y_i\,\omega_i=0$. The relation space after extension to $\F$ is still generated by $B_\C^\perp$. Consequently for every $v\in B$,
\[
  \sum_i v_i a_i\dot y_i=0,\qquad \sum_i v_i a_i y_i\in\C.
\]
Taking universal differentials of these last constant functions gives
\begin{equation}\label{eq:pairing}
  v^t\diag(a_i y_i)\,(d\log y_i)_i=0\qquad (v\in B).
\end{equation}
Let the columns of $P$ be a real basis of $B$. At every sufficiently small positive value of the real parameter the matrix
\[
 P^{\mathsf T}\diag(a_i y_i)P
\]
is positive definite. Its determinant is thus a nonzero germ in $K$. The $b$ equations are independent already on $B\otimes_\R K$ and hence on $V\otimes_\R K$.

Evaluate all the differentials on the dual space $\Omega_K^\vee$. The map
\[
  \xi\longmapsto\big((d\log x_i(\xi))_i,(d\log y_i(\xi))_i\big)
\]
is injective because the $x_i,y_i$ generate $K$. Its image lies in $H\otimes_\R K$ by the integral product relations. As the second projection of $H$ is all of $V$, the $b$ independent equations in \eqref{eq:pairing} impose $b$ independent conditions on $H$. Together with \eqref{eq:lower} and \eqref{eq:irrationality} this gives
\begin{equation}\label{eq:contradiction}
  b+1\le d_K\le s-b\le b,
\end{equation}
a contradiction.
\end{proof}

\section{From a critical point to a differential identity}\label{sec:identity}

For central configurations there is a direct way to verify the hypothesis of Proposition~\ref{prop:dimensions}. Set $c_m=0$, $I=1$, $x_{ij}=r_{ij}$ and $y_{ij}=r_{ij}^{-\alpha}$. Adjoin the coordinates of the points and the multiplier to $K$. In the larger field the equations imply
\begin{align*}
  \sum_{i<j}m_i m_j y_{ij}\,d\log x_{ij}
    &=\sum_{i<j}m_i m_j r_{ij}^{-2}y_{ij}
      (q_i-q_j)\cdot(dq_i-dq_j)\\
    &=\lambda\sum_i m_i q_i\cdot dq_i
      =\tfrac{\lambda}{2}\,dI=0.
\end{align*}
Only the equation for $r_{ij}^2$ was differentiated in the first line. No rule for differentiating irrational powers in a function field has been used. Since the characteristic is zero, the natural map on differentials from a subfield is injective, as follows by extending a transcendence basis. The identity therefore holds in $\Omega_K$.

\begin{lemma}[Choice of a patch]\label{lem:patch}
Every nonempty $C^1$ patch in a real affine space contains a nonempty relatively open subpatch whose complex Zariski closure $Y$ is unchanged by further nonempty relatively open restriction. This closure is irreducible, and every nonempty Zariski open subset of $Y$ meets the subpatch in a relatively open dense set.
\end{lemma}

\begin{proof}
Choose a minimal closure by the descending chain condition. If it had several irreducible components, their intersections with the subpatch would form a finite closed cover. One would contain a nonempty relatively open part, contrary to minimality. The same minimality excludes an open part inside any proper closed subvariety.
\end{proof}

\begin{lemma}[Restriction to a semialgebraic graph]\label{lem:graph}
Let $Y$ be the complex Zariski closure of a real definable germ or of a patch chosen as in Lemma~\ref{lem:patch}. Suppose a coordinate projection $\pi$ sends the germ or patch into a $C^1$ semialgebraic manifold $\Gamma$. On a subset of the chosen real germ or patch that is Zariski dense in $Y$, the points $y$ are smooth on $Y$ and
\[
 d\pi_y\big(T_yY(\R)\big)\subseteq T_{\pi(y)}\Gamma .
\]
In particular a covector at $\pi(y)$ with coefficients rational in the coordinates of $y$ that kills $T_{\pi(y)}\Gamma$ there pulls back to zero over $\C(Y)$. The same holds for alternating forms.
\end{lemma}

\begin{proof}
The ideal of a germ is prime by evaluation in the field of germs. In both cases $Y$ is defined over $\R$ by conjugation invariance. Take a finite polynomial sign description of $\Gamma$ and pull it back by $\pi$. Polynomials vanishing identically on the chosen set vanish on $Y$. The others are nonzero at all sufficiently small parameters of the germ, or on a dense open part of the patch. We can also require a fixed generic Jacobian minor of $Y$ to be nonzero there. The signs persist on a relative neighbourhood of $y$ in $Y(\R)$, which thus maps into $\Gamma$. This proves the inclusion at the selected points.

Using that minor, solve for a basis of the tangent kernel with rational function entries. Evaluating the pulled-back form on this basis gives rational functions vanishing on a Zariski dense set, hence zero. For a covector this is equivalently row dependence on the defining Jacobian over $\C(Y)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:critical}]
If the critical tuples form an infinite set, some coordinate projection contains an open interval by definability. Definable choice gives a critical germ $z(t)\in S$ with $x_j(t)=a+t$ for one index $j$, where $x_i=f_i(z)$. Set $y_i=x_i^\beta$. Take $\Gamma$ to be the graph of $z\mapsto(f_1(z),\ldots,f_n(z),g(z))$. Only the semialgebraic data enter this graph. The $y_i$ are extra coordinates of the lifted germ $(z,x,g(z),y)$.

At a critical point the covector $dg+\beta\sum_i a_i y_i\,dx_i/x_i$ annihilates $T\Gamma$, where $g$ denotes the final graph coordinate. Lemma~\ref{lem:graph} gives $dg+\beta\eta=0$ over $\C(z,x,g,y)$. Exterior differentiation gives $d\eta=0$ in that field. In characteristic zero the inclusion $K=\C(x,y)\subset\C(z,x,g,y)$ induces injections on all exterior powers of differentials, as one sees by extending a transcendence basis. Thus \eqref{eq:closed} holds over $K$. Proposition~\ref{prop:dimensions} contradicts $x_j(t)=a+t$.
\end{proof}

\subsection*{The rational case}

If $\beta=p/q\ne 0$ is rational, then $y_i^q=x_i^p$. Here $H=\{(u,\beta u):u\in V\}$, $s=\dim V$ and $b=0$. The forms $\omega_i$ vanish identically as algebraic differentials. The second map used in \eqref{eq:irrationality} is unavailable. In particular, a continuous family at $\beta=-1$ cannot be ruled out by taking a limit of Proposition~\ref{prop:dimensions}.

\section{Logarithmic perturbations and the rank of a two-form}\label{sec:log}

The logarithm which occurs upon differentiating the exponent has a useful feature even at a rational power.

\begin{theorem}\label{thm:log}
Let $S,f_i,g,a_i$ be as in Theorem~\ref{thm:critical}, and let $p\in\Q\setminus\{0\}$. At the critical points on $S$ of
\[
  g+\sum_i a_i f_i^p\log f_i
\]
the tuple $(f_i)_i$ takes only finitely many values.
\end{theorem}

\begin{proof}
Assume the contrary and choose a definable germ of critical points with a nonconstant tuple $x_i=f_i(z)$. Put $\ell_i=\log x_i$. Project the lifted germ to the semialgebraic graph of $(f,g)$. The ordinary critical covector annihilates that graph's tangent space. Thus Lemma~\ref{lem:graph} gives in $L=\C(z,x,g,x^p,\ell)$
\begin{equation}\label{eq:log}
  dg+\sum_i a_i x_i^p(1+p\ell_i)\,d\log x_i=0.
\end{equation}
Here $g$ stands for $g(z)$. The power rule is valid in $\Omega_L$ for rational $p$, by implicit differentiation. The analogous rule for $\log x_i$ is available only along the given germ. Accordingly set
\[
  \theta_i=d\ell_i-d\log x_i.
\]
These closed forms are killed by $\partial$. Every constant relation among them belongs to $(H_x)_\C^\perp$. At a general smooth point of each prime divisor of a normal projective model of $L$, take a smooth transverse curve with local parameter $t$. In the Laurent expansion along this curve $d\ell_i$ has no $dt/t$ term, since the derivative of a meromorphic function has zero residue. The coefficient of $dt/t$ in $d\log x_i$ is the divisor order of $x_i$. The resulting equations are exactly the divisor rows of Lemma~\ref{lem:residues}.

Take the exterior derivative of \eqref{eq:log} and divide by $p$. This gives $\sum_i a_i x_i^p\theta_i\wedge d\log x_i=0$. Contracting with $\partial$ yields
\[
  \sum_i a_i x_i^p u_i\theta_i=0,\qquad u_i=\dot x_i/x_i.
\]
Lemma~\ref{lem:closed} applies also after extending scalars. Hence the coefficient vector belongs to $H_x^\perp$ after scalar extension. But $u\in H_x$ after scalar extension, by differentiating the constant integral products. Pairing gives
\[
  \sum_i a_i x_i^p u_i^2=0.
\]
On the positive germ all terms are nonnegative. This contradicts the nonconstancy of the tuple.
\end{proof}

The restriction $p\ne0$ matters. On $t>0$ take $f_1=t$, $f_2=1/t$, equal weights and $g=0$. The two logarithms sum to zero. A replacement at this endpoint is $g+\tfrac12\sum_i a_i(\log f_i)^2$, whose critical tuples are again finite. Indeed a varying critical germ would give $dg+\sum_i a_i\ell_i\,d\log x_i=0$ on the lifted closure. Exterior differentiation yields $\sum_i a_i\theta_i\wedge d\log x_i=0$. The same contraction and pairing now give $\sum_i a_i u_i^2=0$, a contradiction.

For instance the derivative of $U_\alpha$ at $\alpha=1$ has only finitely many critical shapes on each smooth semialgebraic stratum of the normalized Newtonian central configurations. Singular limits will be treated in Section~\ref{sec:limits}.

\subsection*{Several parameters}

A several-variable version of the same argument will control both simultaneous limits and the graph of attainable mass derivatives. Consider a $C^1$ patch with coordinates including $x_e>0$ and $\ell_e=\log x_e$. Extra coordinates are allowed. Pass to a subpatch with minimal complex Zariski closure $Y$ by Lemma~\ref{lem:patch}. At a general point $y$ of the patch put
\[
  \mathcal T=T_yY(\R),\qquad
  T_0=T_y(\text{patch})\subseteq\mathcal T .
\]
The equality $d\ell_e=d\log x_e$ holds on $T_0$. The next bound measures the rank available on $\mathcal T$.

\begin{lemma}\label{lem:logrank}
Suppose $dx$ has rank $k$ on $T_0$ throughout the patch. Put $K_0=\ker(d\log x|_{\mathcal T})$. For any positive weights $a_e$ at a general point, the pairing
\[
  K_0\times \mathcal T\longrightarrow\R,\qquad
  (u,v)\longmapsto\sum_e a_e\,d\ell_e(u)\,d\log x_e(v)
\]
has rank at least $k$. In particular, on $\mathcal T$ one has
\[
  \operatorname{rank}\Bigl(\sum_e a_e\,d\ell_e\wedge d\log x_e\Bigr)
  \ge 2k .
\]
\end{lemma}

\begin{proof}
Put $H=H_x$ as in Lemma~\ref{lem:residues}, $r=\dim H$, and $\theta_e=d\ell_e-d\log x_e$. The forms $\theta_e$ have rank $r$ over $\C(Y)$. Indeed, the residues of $d\ell_e$ vanish, so every constant relation belongs to $H_\C^\perp$. Conversely a constant integral product of the $x_e$ gives a constant linear combination of the $\ell_e$ on the patch and hence on $Y$. These relations span $H_\C^\perp$.

To see that they generate all relations, express a dependent form as $\sum h_j\theta_j$ in an independent sublist. Contract $\sum dh_j\wedge\theta_j=0$ with actual tangent vectors of the patch. At general points the sublist remains independent on $\mathcal T$ while killing all of $T_0$. Thus each $h_j$ has zero derivative on an open subpatch. It is constant there on a ball in local coordinates and therefore constant on $Y$. This is the several-variable form of Lemma~\ref{lem:closed}.

Let $U=d\log x(\mathcal T)$ and $C=d\ell(K_0)$. Both lie in $H$ by the constant product relations. Writing all ranks on $\mathcal T$, we obtain
\[
 \begin{aligned}
  \dim U+\dim C
    &=\operatorname{rank}(d\log x,d\ell)
      =\operatorname{rank}(\theta,d\log x)\\
    &=r+\operatorname{rank}(d\log x|_{\ker\theta})\ge r+k ,
 \end{aligned}
\]
since $T_0\subseteq\ker\theta$. In the inner product with diagonal weights $a_e$, the pairing of $C$ with $U$ has rank at least
\[
  \dim C+\dim U-r\ge k.
\]
The stated two-form restricts to this pairing on $K_0\times \mathcal T$ and vanishes on $K_0\times K_0$. Choose $k$ vectors in $K_0$ and $k$ in $\mathcal T$ giving an invertible pairing matrix $P$. The resulting matrix of the two-form has blocks $\left(\begin{smallmatrix}0&P\\-P^t&*\end{smallmatrix}\right)$ and is invertible.
\end{proof}

\section{Limits at a prescribed exponent}\label{sec:limits}

A prescribed definable mass path $m'(h)\to m$ gives a useful comparison. A sufficiently small punctured interval about $\alpha_0$ avoids $E_N$. Normalize all positions with the limiting masses $m$. At each $h$ this fixes the scale of each distance list uniquely. Cell decomposition over $h$ and Corollary~\ref{cor:uniform} give at most $B_N$ graph branches on each side after shrinking the interval. By monotonicity each bounded branch has a limit, giving at most $2B_N$ limits in all. We now prescribe only the first derivative.

\begin{theorem}\label{thm:limits}
Fix $N,D$, a positive mass vector $m$, a real vector $v$ of the same length, and $\alpha_0>0$. Consider all sequences of central configurations with
\begin{equation}\label{eq:limits}
  h=\alpha-\alpha_0\longrightarrow 0,\qquad h\ne 0,
  \qquad m'=m+hv+o(|h|).
\end{equation}
Among all these sequences there are only finitely many possible limit shapes. No normalized sequence has a collision limit. The number of limit shapes is bounded by a constant depending only on $N$. These conclusions still hold on $c_m=0$, $I_m=1$ with exact stationarity replaced by $\|d_q(I_{m'}^{\alpha/2}U_{\alpha,m'})\|=o(|h|)$.
\end{theorem}

The assertion includes fixed masses when $v=0$. To see why prescribing a derivative leaves more freedom than prescribing a path, consider the analytic family $y^2+h^2x^2-2\mu x$. For $h\ne0$ its only critical point is $(\mu/h^2,0)$. The path $\mu=0$ gives only the origin, whereas $\mu=h^2 x_*=o(|h|)$ gives any prescribed $(x_*,0)$. Thus a bound on the size of each punctured fibre alone cannot prove Theorem~\ref{thm:limits}.

We use a specialization argument that also applies to the higher degree forms needed in Section~\ref{sec:simultaneous}. Regular forms below may be written locally as sums of products of regular functions and their differentials. Identities are read in the exterior algebra of the indicated function field.

\begin{lemma}[Specialization]\label{lem:specialization}
Let $Y$ be an irreducible complex algebraic variety and $h$ a regular function on $Y$ that is not identically zero. Let $\eta,\xi$ be regular forms of degrees $j+1,j$ satisfying
\[
    \eta+d\log h\wedge\xi=0\qquad\text{over }\C(Y).
\]
For every irreducible subvariety $W\subseteq\{h=0\}$ one has $\xi|_W=0$ over $\C(W)$. In particular, if $\omega$ is a regular one-form and $d(h\omega)=0$, then $\omega|_W=0$.
\end{lemma}

\begin{proof}
If $W$ is locally closed, first replace it by its closure. This does not change its function field. Blow up $Y$ along $W$ and normalize. The blow-up is proper, is an isomorphism away from $W$, and makes the ideal of $W$ invertible~\cite[Chap.~II, Prop.~7.13]{Har77}, \cite[Tag~01OF]{Stacks}. Normalization is finite and surjective~\cite[Tag~0BXR]{Stacks}. The inverse image of $W$ is the support of an effective Cartier divisor. Since the composite is proper and surjective, some prime divisor $D_0$ in this support dominates $W$. This also works when $W$ has codimension one.

The normal model is smooth at a general smooth point of $D_0$. Write $h=t^\nu u$ with $t$ a local equation of $D_0$, $u$ a unit and $\nu>0$. Suppressing pullbacks, multiplication by $t$ gives
\[
    t\eta+(\nu\,dt+t\,du/u)\wedge\xi=0.
\]
Evaluate first in the \emph{ambient} exterior cotangent space at $t=0$. Then $dt\wedge\xi=0$, so the purely tangential component of $\xi$ vanishes. Only now restrict to $D_0$. Dominance and the injection on exterior powers for $\C(W)\subseteq\C(D_0)$ give $\xi|_W=0$. For the last assertion take $\eta=d\omega$ and $\xi=\omega$ after dividing $d(h\omega)=0$ by $h$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:limits}]
Write $I_{m'}$ for inertia about the centre of mass of $m'$. On the open set of collision-free configurations use the function
\[
  F(q,m',\alpha)=I_{m'}(q)^{\alpha/2}U_{\alpha,m'}(q).
\]
It is invariant under similarities. Its full differential in $q$ vanishes precisely at central configurations, as follows by differentiation with $\lambda=U_{\alpha,m'}/I_{m'}$. Define
\[
  f(q)=F(q,m,\alpha_0),\qquad
  G(q)=(\partial_\alpha F+D_m F[v])(q,m,\alpha_0).
\]
Use representatives $q_h$ with $c_m=0$ and $I_m=1$, even though the equations at $q_h$ use $m'$. Near a collision-free limit $q$, Taylor expansion in the parameters is locally uniform in position. It gives
\[
 0=\nabla_qF(q_h,m',\alpha_0+h)
   =\nabla f(q_h)+h\nabla G(q_h)+o(|h|).
\]
Consequently
\begin{equation}\label{eq:gradient}
  \frac{\nabla f(q_h)}{h}\longrightarrow -\nabla G(q).
\end{equation}
No estimate on the rate of $q_h\to q$ enters this step.

For irrational $\alpha_0$ every collision-free limit is central by continuity, so finiteness follows from Theorem~\ref{thm:irrational}. Suppose now that $\alpha_0$ is rational. We give algebraic coordinates for the limiting argument. Write $\alpha_0=A_0/B_0$ in lowest terms, and for the variable configuration $z$ adjoin nonzero variables
\[
  s_e^{2B_0}=|z_i-z_j|^2\quad(e=ij),\qquad s_0^{2B_0}=I_m(z).
\]
The squared norms on the complex space are bilinear. The positive roots give the physical branch. In these variables $f=s_0^{A_0}\sum_e w_e s_e^{-A_0}$, with $w_{ij}=m_i m_j$. Differentiating the displayed algebraic equations gives $df=\sum_j F_j\,dz_j$ with regular coefficients on this open set. On the positive branch $F_j=\partial_j f$.

On this root cover take the complex Zariski closure of the graph $h\zeta_j=F_j$ for $h\ne0$, still keeping all roots nonzero. Every irreducible component $Y$ meets the locus $h\ne0$, and
\[
  df=h\sum_j\zeta_j\,dz_j\qquad\text{over }\C(Y).
\]
Since $d^2 f=0$, Lemma~\ref{lem:specialization} gives $\sum_j\zeta_j\,dz_j=0$ on every irreducible subvariety of the special fibre.

The set of limits in \eqref{eq:limits} is definable in the real exponential field. Indeed take the closure of the normalized solution set in the variables $(q,h,(m'-m)/h)$ and take the fibre at $(0,v)$ in the last two variables, excluding collisions. If infinitely many distance tuples occurred, definable choice would give a germ of such limits $q(s)$ with a varying distance tuple. By \eqref{eq:gradient} the germ
\[
  (q(s),(s_e(q(s)))_e,s_0(q(s)),0,-\nabla G(q(s)))
\]
lies in the auxiliary closure. Its complex Zariski closure is irreducible since the germs form a field. Apply Lemma~\ref{lem:specialization} to this closure in a component $Y$ containing it. In the field of these germs we have
\begin{equation}\label{eq:limit-form}
  \sum_j(\partial_j G)(q)\,dq_j=0.
\end{equation}
The coefficients $\partial_jG$ are ordinary partial derivatives in position space. In particular \eqref{eq:limit-form} does not replace them by the universal differential of a field element involving logarithms. The exponent derivative at fixed positions is
\[
 G_0(q)=\partial_\alpha F(q,m,\alpha_0)
 =I_m^{\alpha_0/2}\left(
  \tfrac12 U_{\alpha_0,m}\log I_m
       -\sum_e w_e x_e^{-\alpha_0}\log x_e\right),
 \qquad x_e=r_e .
\]
Set $g_0=D_m F[v]$ at $(m,\alpha_0)$, so $G=G_0+g_0$. The mass derivative is taken with $q$ fixed, so $g_0$ is algebraic on the positive root cover. In the pairing with $dq$, terms from differentiating the inertia factor vanish by $I_m=1$ and $dI_m=0$. Adjoin $x,x^p,\ell=\log x$ with $p=-\alpha_0$. Applying the ordinary chain rule to the coefficients from $G_0$ and the algebraic power rule to $g_0$ gives \eqref{eq:log} with $a_e=w_e$ and $g=-g_0$. In particular the factor $1+p\ell_e$ arises before taking any exterior derivative. The differential argument following \eqref{eq:log} forbids a varying tuple. The family of these finite sets of tuples is definable jointly in $(m,v,\alpha_0)$ by quantifying the approximating shapes in the closure test with the base parameters held fixed. It is enough to work in dimension $N-1$ by the Gram matrix description. Cell decomposition thus gives a bound depending only on $N$.

It remains to exclude collisions. In fact it suffices that $m'\to m>0$, $\alpha\to\alpha_0>0$ and the full position gradient be bounded on the fixed normalization $c_m=0$, $I_m=1$. Put $U=U_{\alpha,m'}$, $I'=I_{m'}$ and $\lambda=U/I'$. Directly,
\[
 \frac{\nabla_{q_i} F}{\alpha(I')^{\alpha/2}}
 =m'_i\left(\lambda(q_i-c_{m'})
      -\sum_{j\ne i}m'_j r_{ij}^{-\alpha-2}(q_i-q_j)\right).
\]
The representatives are bounded and $I'\to1$. At a collision limit let $C$ run over the nonsingleton classes of coincident points, let $c_C$ be the centre of each class for the current masses $m'$, and put $I_C=\sum_{i\in C}m'_i|q_i-c_C|^2$. Pair the identity with $q_i-c_C$ and sum over $i\in C$. The left side and the exterior terms are $o(1)$ because the displacements tend to zero and all exterior distances stay bounded below. The internal pairs give their full potential $U_C$, hence $U_C=\lambda I_C+o(1)$. As $U\to\infty$ and $I_C\to0$, each $U_C/U$ tends to zero. Their sum tends to one, a contradiction.
\end{proof}

The same proof allows $\|\nabla_qF(q_h,m',\alpha_0+h)\|=o(|h|)$ on the fixed normalization. The expansion still gives \eqref{eq:gradient}, and the collision estimate still applies. For uniform finiteness, include the gradient divided by $|h|$ in the fibrewise closure test and set its limiting value to zero. Fixing scale matters because dilation can make the position gradient of $F$ arbitrarily small.

At $\alpha_0=1$ and $v=0$ a hypothetical family of Newtonian shapes at fixed masses could therefore contain only finitely many limits with $m'-m=o(|\alpha-1|)$. A family confined to the Newtonian fibre remains possible.

\section{Simultaneous limits}\label{sec:simultaneous}

For the joint problem normalize the masses to sum one and put
\[
 \Delta=\{m\in\R^N:m_i>0,\ \textstyle\sum_i m_i=1\},\qquad
 E=\{w\in\R^N:\textstyle\sum_i w_i=0\}.
\]
Use the affine coordinates $M_1,\ldots,M_n$, $n=N-1$, on $\Delta$, eliminating $M_N=1-\sum_{\nu=1}^n M_\nu$. Scaling all masses by a common factor preserves similarity classes. We identify covectors and vectors in the full Euclidean position coordinates, with the usual norm.

Fix a positive rational $\alpha_0$, a limiting mass $m\in\Delta$ and a dimension $D$. For $s\ge1$ take collision-free targets $Z_a$ with $c_m(Z_a)=0$ and $I_m(Z_a)=1$. An ordered tuple of distance lists $(x(Z_1),\ldots,x(Z_s))$, with repetitions allowed, belongs to $\mathcal A_s(m)$ if there is a sequence satisfying
\begin{equation}\label{eq:simultaneous}
 \begin{gathered}
   M\in\Delta,\quad M\longrightarrow m,\qquad
   0\ne h\longrightarrow0,\qquad Q_a\longrightarrow Z_a
       \quad(1\le a\le s),\\
   \max_{1\le a\le s}
      \|d_q F(Q_a,M,\alpha_0+h)\|=o(|h|).
 \end{gathered}
\end{equation}
The approximating configurations $Q_a$ need not be normalized. Each tuple may choose its own sequence. Within a tuple the same $M,h$ work for every entry at each step, with no bound on $\|M-m\|/|h|$. We suppress $\alpha_0,D$ in the notation. For the definability of $\mathcal A_s(m)$ take the fibrewise closure of the graph including the residuals divided by $|h|$, keeping $m,\alpha_0$ fixed in the test. Limits have residual quotient zero. This uses the real exponential field. In Section~\ref{sec:varying} we return to exact solutions and allow a first-order mass variation specified separately for each target.

Every target is central by continuity. Exact solutions qualify, even with separate additional mass errors $o(|h|)$, by local boundedness of the mixed derivatives of $F$. For general analytic families, a residual of order $o(|h|)$ need not imply approximation by exact critical points. For example, $y^2+h^2x$ has gradient of norm $h^2$ at every $(x,0)$ but no critical points for $h\ne0$. For $F$ itself, an $O(|h|)$ tolerance would admit every central tuple by taking $M=m$, $Q_a=Z_a$. Appendix~\ref{sec:residuals} relates \eqref{eq:simultaneous} to the planar multiplier-one slice.

\begin{theorem}\label{thm:simultaneous}
For fixed $N$ and $\alpha_0\in\Q_{>0}$ there is a finite Nash stratification of $\Delta$ over the field $\R_{\rm alg}$ of real algebraic numbers such that for every stratum $B$, every $m\in B$ and every $s\ge1$,
\begin{equation}\label{eq:simdim}
  \dim\mathcal A_s(m)\le c=\operatorname{codim}_\Delta B
    \le N-1-b_m,\qquad b_m=\trdeg_{\Q}\Q(m_1,\ldots,m_N).
\end{equation}
The stratification can be chosen simultaneously for all Euclidean dimensions and compatibly with Theorem~\ref{thm:strata} on $\Delta$. Dimension here is real definable dimension.
\end{theorem}

For unnormalized masses the transcendence degree is taken after division by their sum. A generic choice of $N-b_m$ distinct shapes on any nonconstant Nash arc of central shapes cannot satisfy \eqref{eq:simultaneous}. Indeed, on a subarc parametrized injectively by a distance coordinate, the product has dimension $N-b_m>c$. The closure of its attainable part has smaller dimension. For $c=0$ even $\mathcal A_1(m)$ is finite.

We prove the dimension bound by comparing two ranks on one algebraic tangent space. First, the common mass coordinates give an upper bound on a semialgebraic set at the fixed exponent. Then the logarithms of all the distances give a lower bound on the closure of a lifted patch. Neither step requires a smooth critical locus.

\subsection*{An auxiliary set at the fixed exponent}

Write $Q=(Q_1,\ldots,Q_s)$, label its scalar coordinates by $j$, and set
\[
 L(Q,M)=\sum_{a=1}^s F(Q_a,M,\alpha_0),\qquad
 \mathcal G(Z)=\sum_{a=1}^s G_0(Z_a).
\]
Here $G_0=\partial_\alpha F(\,\cdot\,,m,\alpha_0)$. Take the Euclidean closure of the graph
\[
 \bigl(M,Q,h,h^{-1}L_Q(Q,M)\bigr),\qquad
 M\in\Delta,\quad Q_a\ \text{collision-free},\quad h\ne0 ,
\]
where $L_Q=d_Q L$. Write $\Lambda_s$ for the triples $(m,Z,\zeta)$ with $(m,Z,0,\zeta)$ in this closure, $m\in\Delta$ and each $Z_a$ collision-free. There is no normalization on $Q$ or $Z$ in this definition. In $\Lambda_s|_m$ we fix the limiting mass only after taking the total closure, so that $M$ may vary. This auxiliary set $\Lambda_s$ is semialgebraic over $\R_{\rm alg}$ by the positive root construction at the rational exponent $\alpha_0$.

For normalized targets the test is
\begin{equation}\label{eq:lambdatest}
  (x(Z_1),\ldots,x(Z_s))\in\mathcal A_s(m)
  \quad\Longleftrightarrow\quad
  (m,Z,-d_Q\mathcal G(Z))\in\Lambda_s .
\end{equation}
Indeed, with $L_\alpha(Q,M)=\sum_a F(Q_a,M,\alpha)$, expand
\[
 d_Q L_{\alpha_0+h}(Q,M)=L_Q(Q,M)
   +h\,\left.\partial_\alpha d_Q L_\alpha(Q,M)\right|_{\alpha_0}
   +O(h^2).
\]
The coefficient of $h$ tends to $d_Q\mathcal G(Z)$, and the remainder is locally uniform. The constant term uses the current $Q,M$, so division by $h$ gives both implications with the same sequence regardless of the rate of $M\to m$. Different normalized representatives are related by orthogonal transformations, which act independently on the blocks and preserve the norms.

\subsection*{Stratifying the mass projection}

A Nash manifold is a real analytic semialgebraic manifold. We use Nash strata for the base and only a partition into Nash manifolds for the source. All submersions below have surjective differentials. We make no requirement that a source piece cover the entire stratum.

\begin{lemma}[Mass projection]\label{lem:projection}
Let $X_1,\ldots,X_\ell$ be finitely many semialgebraic sets with coordinate projections to the same semialgebraic mass space $P$. There are a finite Nash stratification of $P$ and finite Nash partitions of the $X_i$ such that each source piece maps submersively into one stratum. If the input is defined over $\R_{\rm alg}$, the partitions and stratification can be chosen over that field.
\end{lemma}

\begin{proof}
Partition the current target into Nash manifolds. For each such manifold $B$ partition the inverse images into Nash manifolds, using semialgebraic decomposition \cite[\S9.1]{BCR98}. For each restricted projection take the points where its differential has rank less than $\dim B$. Their images have smaller dimension by the Nash version of Sard's theorem~\cite[Thm.~9.6.2]{BCR98}, as do their closures in $B$. Remove the union of these closures from $B$. The source pieces over the remaining open set are submersive there. Repeat on the removed set, partitioning its inverse images afresh and recomputing the ranks on the new pieces. The target dimension strictly decreases.

Finally take a Nash stratification compatible with the resulting target partition and satisfying the frontier condition \cite[Thm.~9.1.6, Def.~9.1.7 and Prop.~9.1.8]{BCR98}. The inverse image of a refined stratum under a submersion is a Nash manifold, and the restricted map is still a submersion by the tangent-space description of an inverse image. This also allows later common refinements. For data over $\R_{\rm alg}$, use semialgebraic decompositions over that real closed field. Rank conditions, projection and closure preserve the field of definition by quantifier elimination. Any generic linear changes in the stratification may be chosen over the same field by real closed field transfer.
\end{proof}

\subsection*{The upper rank bound}

On the position and covector coordinates of $\Lambda_s$ put
\[
 \Theta=\sum_j\zeta_j\,dZ_j,\qquad
 \Omega=d\Theta=\sum_j d\zeta_j\wedge dZ_j .
\]

\begin{lemma}\label{lem:upperrank}
Let $S$ be a Nash piece of $\Lambda_s$ whose projection to its mass stratum $B$ is a submersion. If $c=\operatorname{codim}_\Delta B$, then at every point of $S$ the vertical tangent space satisfies
\begin{equation}\label{eq:upperrank}
    \operatorname{rank}(\Omega|_{\ker dm})\le 2c .
\end{equation}
Here $dm$ is the differential of the mass projection on $S$.
\end{lemma}

\begin{proof}
Write $\alpha_0=A_0/B_0$ in lowest terms. As in Section~\ref{sec:limits}, adjoin nonzero $2B_0$th roots of every squared distance and of each $I_M(Q_a)$. For the complexification use the bilinear squared norms. The mass coordinates are the $n=N-1$ affine coordinates on $\Delta$. On this cover $L$, $L_Q$ and $P_\nu=\partial_{M_\nu} L$ are regular, by differentiating the root equations. Here $P_\nu$ includes the contribution from eliminating $M_N$. The positive roots recover the ordinary derivatives.

Take the complex Zariski closure on the cover of $h\zeta_j=L_{Q_j}$ with $h\ne0$. On each irreducible component $Y$, $h$ is not identically zero. Use $\Theta=\sum_j\zeta_j\,dQ_j$ and $\Omega=d\Theta$ on this graph. Since
\[
 dL=h\Theta+\sum_{\nu=1}^n P_\nu\,dM_\nu ,
\]
exterior differentiation and division by $h$ give
\begin{equation}\label{eq:sharedmass}
 \Omega+d\log h\wedge\Theta
     =h^{-1}\sum_{\nu=1}^n dM_\nu\wedge dP_\nu .
\end{equation}
Let $\sigma$ be the exterior product of any $n-c$ different mass coordinate differentials, with empty product $1$. Take the $(c+1)$st exterior power of \eqref{eq:sharedmass} and wedge with $\sigma$. Every term on the right contains $n+1$ mass differentials from a single list of length $n$, independently of $s$. Since $(d\log h\wedge\Theta)^2=0$, the result is
\[
 \Omega^{c+1}\wedge\sigma+
 (c+1)d\log h\wedge\Theta\wedge\Omega^c\wedge\sigma=0 .
\]
For each irreducible $W\subseteq Y\cap\{h=0\}$, apply Lemma~\ref{lem:specialization} before restricting the forms. The normal differential on the smooth model detects the tangential component and yields $\Theta\wedge\Omega^c\wedge\sigma=0$ over $\C(W)$. Only then take the exterior derivative on $W$. Since $d\Theta=\Omega$ and $d\Omega=d\sigma=0$, we obtain $\Omega^{c+1}\wedge\sigma=0$ over $\C(W)$.

To pass to $S$, start with any nonempty relatively open patch of $S$ and lift it by the positive roots at $h=0$. Each lifted point belongs to the algebraic closure just constructed. Indeed, the approximating sequence in the definition of $\Lambda_s$ lifts by continuous positive roots, which stay nonzero at the limit. By Lemma~\ref{lem:patch} shrink the lift to have irreducible closure $W$. It lies in a component $Y$ and in $\{h=0\}$. At general points the two identities on $W$ pull back to the lifted patch, hence to the corresponding open part of $S$. This step uses only inclusion of the lifted real limits in the algebraic special fibre.

At such a point choose $\sigma$ nonzero on $T_mB$ and lift a basis of $T_mB$ to $T S$ by submersivity. Evaluate $\Omega^{c+1}\wedge\sigma$ on $2c+2$ vertical vectors and these $n-c$ lifts. Only the term in which $\sigma$ receives all the lifts can survive. Thus $(\Omega|_{\ker dm})^{c+1}=0$, proving \eqref{eq:upperrank} there. We started in an arbitrary open patch, and the vertical spaces vary continuously. The rank bound is closed by the minor criterion, so it holds throughout $S$.
\end{proof}

The use of one mass vector in \eqref{eq:sharedmass} is essential. Independent perturbations would introduce a different list of mass differentials for every member.

\subsection*{The lower rank bound}

\begin{proof}[Proof of Theorem~\ref{thm:simultaneous}]
Before fixing $m$, apply Lemma~\ref{lem:projection} over $\Delta$ simultaneously to the sets $\Lambda_s$ for $1\le s\le N$ and $1\le D\le N-1$. Include the normalized central incidences at $\alpha_0$ in these dimensions and the planar incidence in the slice $q_1=0$, $q_2=(1,0)$ used below. These are finitely many semialgebraic sets over $\R_{\rm alg}$ by positive root lifting. The resulting mass stratification is defined over that field.

Fix $m\in B$ and first take $s\le N$, $D\le N-1$. Let a smooth definable patch of $\mathcal A_s(m)$ have dimension $k$. Lift it by definable choice to normalized $Z$ and put $\zeta=-d_Q\mathcal G(Z)$. By \eqref{eq:lambdatest} and cell decomposition we may shrink to an open subpatch with a $C^1$ lift in one source piece $S$ over $B$. Write $S_m$ for its fibre at $m$, viewed in the $(Z,\zeta)$ coordinates. List the edges of all members together, writing $x_e$ for their distances and $w_e=m_i m_j$ for the corresponding weights. Adjoin $x,x^p,\ell=\log x$ with $p=-\alpha_0$, and choose a minimal closure $Y$ by Lemma~\ref{lem:patch}. On the actual lifted patch $dx$ has rank $k$, since projection to $x$ recovers the original distance patch. This makes no assumption on the affine dimensions or stabilizers.

At a general point $y$ of the lift put $\mathcal T=T_yY(\R)$. The fibre $S_m$ is a smooth semialgebraic manifold by submersivity. Lemma~\ref{lem:graph} applied to its polynomial sign description gives the inclusion
\[
 d\operatorname{pr}_{Z,\zeta}(\mathcal T)
    \subseteq T_{(Z,\zeta)}S_m
    =\ker\bigl(dm|_{T_{(m,Z,\zeta)}S}\bigr) ,
\]
where vertical vectors are identified with their $(Z,\zeta)$ components. Pullback cannot increase rank, so Lemma~\ref{lem:upperrank} bounds the rank of $\Omega$ on $\mathcal T$ by $2c$.

To bound the same pullback from below, compute the ordinary position gradient of $-\mathcal G$ first. On each block $I_m=1$ and $dI_m=0$ in $\C(Y)$. As in \eqref{eq:limit-form}, the inertia terms therefore drop out. The pairing with $dZ$ and its algebraic exterior derivative give
\begin{align}
  \Theta=\sum_j\zeta_j\,dZ_j
     &=\sum_e w_e x_e^p(1+p\ell_e)\,d\log x_e,
       \label{eq:simform}\\
  \Omega=\sum_j d\zeta_j\wedge dZ_j
     &=p\sum_e w_e x_e^p\,d\ell_e\wedge d\log x_e .
       \label{eq:simtwo}
\end{align}
Only the rational power $x_e^p$ is differentiated by the algebraic power rule. In particular $d\ell_e$ is kept distinct from $d\log x_e$. Since $p\ne0$ and $w_e x_e^p>0$, Lemma~\ref{lem:logrank} and the preceding inclusion give
\[
 2k\le\operatorname{rank}\bigl(\Omega|_{\mathcal T}\bigr)\le 2c .
\]
The lower bound uses the algebraic tangent space. On the actual patch the two-form in \eqref{eq:simtwo} vanishes.

For $s>N$, a set of dimension greater than $c$ would have a projection onto $c+1$ scalar distance coordinates with interior. These coordinates involve at most $c+1\le N$ members. Forgetting the other members preserves \eqref{eq:simultaneous}, a contradiction.

Every configuration spans an affine space of dimension at most $N-1$. For $D>N-1$, translate and rotate each approximating member into $\R^{N-1}$, taking its first point to the origin. The position gradient is a linear combination of differences of points in each block, so its norm is unchanged. Passing to a common subsequence gives converging representatives by boundedness, and a final translation centres the limits. Conversely, embedding into higher dimension preserves the residual norm. Thus no further strata are needed. The same identification by distances applies to the central incidences for the conclusions of Theorem~\ref{thm:strata}.

Finally, let $d_B=\dim B$. Every projection of $B$ to $d_B+1$ mass coordinates has empty interior and is semialgebraic over $\R_{\rm alg}$. It lies in the zero set of a nonzero polynomial over that field. Indeed, a point where all nonzero polynomials in a sign description are nonvanishing would be interior. Thus no $d_B+1$ coordinates can be algebraically independent over $\R_{\rm alg}$, or equivalently over $\Q$. This proves $b_m\le d_B$ and hence \eqref{eq:simdim}. See also \cite[Props.~2.8.2 and~2.8.14]{BCR98}.
\end{proof}

\subsection*{One stratification for the dimension bound}
Define $\mathcal A_s(m)$ by \eqref{eq:simultaneous} for every real $\alpha_0>0$. For fixed $N$, one stratification suffices for \eqref{eq:simdim} at all these exponents. Indeed, refine the finitely many stratifications for $\alpha_0\in E_N$ over $\R_{\rm alg}$. Refinement can only increase the codimension, and the transcendence degree bound holds on every refined stratum. Outside $E_N$ each $\mathcal A_s(m)$ lies in a finite Cartesian power of $X_{\alpha_0,m}^D$ by continuity. This observation concerns the dimension inequality only. The auxiliary semialgebraic construction above uses rationality of the fixed exponent.

\subsection*{Finite samples}

\begin{corollary}\label{cor:samples}
There is a positive integer $C_N$ depending only on $N$ with the following property. Let $S$ consist of $L\ge1$ distinct normalized central shapes at $(m,\alpha_0)$, with $m\in B$ and $c$ as in Theorem~\ref{thm:simultaneous}. For every $1\le s\le N$ with $\mathcal A_s(m)\ne\varnothing$,
\begin{equation}\label{eq:samples}
 \#\bigl(\mathcal A_s(m)\cap S^s\bigr)
 \le C_N L^{\dim\mathcal A_s(m)}\le C_N L^c .
\end{equation}
The count is zero for an empty limit set. In particular,
\begin{equation}\label{eq:fraction}
 \frac{\#\bigl(\mathcal A_N(m)\cap S^N\bigr)}{L^N}
 \le C_N L^{-(N-c)}\le C_N L^{-(1+b_m)} .
\end{equation}
If $L>C_N$, one can select at most $c+1$ distinct members of $S$ which cannot be approached simultaneously. In particular, any set all of whose subsets of size at most $c+1$ can be approached simultaneously has cardinality at most $C_N$, even when different subsets use unrelated sequences.
\end{corollary}

\begin{proof}
For each $s\le N$ and $D\le N-1$ the family of sets in \eqref{eq:simultaneous} is definable jointly in $(m,\alpha_0)$ when we allow \emph{all} real $\alpha_0>0$ in the definition. Indeed, take the fibrewise closure of the graph including the residuals divided by $|h|$, keeping $m,\alpha_0$ fixed in the quantifiers. Use cell decomposition with these parameters first, followed by the scalar distance coordinates grouped by member. Now fix a rational $\alpha_0$ and a mass $m$. For any $s\le N$ let $d_s=\dim\mathcal A_s(m)$ if this set is nonempty. Every fibre cell has at most $d_s$ free scalar coordinates. In $S^s$ each such coordinate has at most $L$ possible values. All the other coordinates are single-valued functions of earlier coordinates, so each cell contributes at most $L^{d_s}$ tuples. Take the maximum of the cell counts over the finitely many $s,D$, reducing larger dimensions as in Theorem~\ref{thm:simultaneous}. This proves \eqref{eq:samples} by \eqref{eq:simdim}, without decomposing over a set of rational exponents. Taking $s=N$ gives \eqref{eq:fraction} since $N-c\ge 1+b_m$.

If every subset of at most $c+1$ shapes is attainable simultaneously, so is every ordered tuple in $S^{c+1}$, by repeating members when needed. Then $L^{c+1}\le C_N L^c$. The same conclusion for infinite sets follows by considering their finite subsets.
\end{proof}

The constants play different roles. Near $\alpha_0$ with $h\ne0$, $B_N$ bounds the size of each exact fibre. Thus an exact tuple converging along one common sequence has at most $B_N$ distinct limits, since entries with distinct limits are eventually distinct. The constant $C_N$ bounds sample counts even when each tuple chooses a different sequence and the gradient residuals are $o(|h|)$. Neither argument supplies a numerical value.

\medskip
\noindent\textit{Tuples of arbitrary length.} Keep $S,L,m,\alpha_0,c$ as in Corollary~\ref{cor:samples} and now allow any tuple length $s\ge1$. Set $B_*=C_N$. For some integer $D_*$ depending only on $N$,
\[
 \#\bigl(\mathcal A_s(m)\cap S^s\bigr)\le D_* B_*^s L^c
 \qquad(s\ge1).
\]
Indeed every subset of the distinct entries of one attainable tuple inherits its witnessing sequence. The last assertion of Corollary~\ref{cor:samples} therefore bounds the number of these entries by $B_*$. This use of the corollary allows approximate solutions. It is separate from the sample assertion in which different subsets may use different sequences.

List the distinct entries in order of first appearance. For each $1\le j\le B_*$ repeat the parameter-first cell decomposition above for $\mathcal A_j$, including $j>N$ if necessary. Theorem~\ref{thm:simultaneous} gives the same dimension bound $c$ at every such length. For each $j$ the number of lists is at most $D_j L^c$, where $D_j$ can be chosen uniformly over the base parameters and the finitely many reduced dimensions. Thus $D_*=\sum_{j=1}^{B_*}D_j$ is fixed once $N$ is fixed. For each list at most $B_*^s$ words of length $s$ encode the positions of its entries.

At $\alpha_0=1$, to rule out an infinite Newtonian fibre it would suffice to show that such a fibre yields arbitrarily large samples with the fraction in \eqref{eq:fraction} bounded below by a positive constant. This additional step remains open.

\subsection*{A polynomial obstruction involving the exponent derivative}

The same rank bounds give a necessary relation between the target parameters and the covector obtained from the exponent derivative.

\begin{proposition}\label{prop:polynomial}
Let $s\le N$, $D\le N-1$, and let $t\mapsto Z(t)$ be a Nash family of $s$ normalized central configurations for $(m,\alpha_0)$ on a connected open semialgebraic set $U\subset\R^d$. Suppose the joint distance map has rank $d>c$ at some point of $U$. There is a nonzero real polynomial $P(t,u)$ in $2d$ variables such that
\[
  P\bigl(t,-d_t(\mathcal G\circ Z)(t)\bigr)=0
\]
whenever the distance tuple of $Z(t)$ lies in $\mathcal A_s(m)$. The displayed expression does not vanish identically on any open subset of $U$.
\end{proposition}

\begin{proof}
Consider the semialgebraic set
\[
  \mathcal P=\{(t,u):t\in U,\ u=DZ(t)^\top\zeta,\
                       (m,Z(t),\zeta)\in\Lambda_s\}.
\]
If $\mathcal P$ is empty one may take $P=1$. Otherwise, on a smooth patch of maximal dimension choose a smooth semialgebraic lift $\zeta$ into one source piece after shrinking the patch. Since $\sum_i u_i\,dt_i=\sum_j\zeta_j\,dZ_j$, the restriction of $\omega=\sum_i du_i\wedge dt_i$ to its tangent space $V$ has rank at most $2c$ by Lemma~\ref{lem:upperrank}. Thus
\[
  \dim V-2c\le\dim(V\cap V^\omega)\le 2d-\dim V .
\]
It follows that $\dim\mathcal P\le d+c<2d$. Choose a nonzero polynomial vanishing on $\mathcal P$ by semialgebraicity. The necessary equation follows from \eqref{eq:lambdatest}.

To prove nonidentity, start on any nonempty open subset of $U$. A $d\times d$ minor of the distance differential that is nonzero at one point remains nonzero on a dense open set by analyticity and connectedness. Shrink to a patch of rank $d$. Use the \emph{full} graph $u=-d_t(\mathcal G\circ Z)$ there, with no attainability restriction. Include $Z$, its first derivatives, $x,x^p,\ell$ and $\zeta=-d_Q\mathcal G(Z)$ in a minimal closure as before. The Nash chain rule $dZ=DZ(t)\,dt$ holds algebraically on this closure, by implicit differentiation over $\C(t)$ on a general branch. Thus \eqref{eq:simform} and \eqref{eq:simtwo} give
\[
  \sum_i du_i\wedge dt_i
     =p\sum_e w_e x_e^p\,d\ell_e\wedge d\log x_e .
\]
The right side has rank at least $2d$ on the algebraic tangent space by Lemma~\ref{lem:logrank}. The projection to $(t,u)$ must therefore have rank $2d$. Its image is Zariski dense in $\C^{2d}$, so the chosen polynomial cannot vanish on the full graph over an open subset. On the ordinary tangent space of the gradient graph the form on the left would vanish.
\end{proof}

This is an existence result for a polynomial in $(t,u)$. It gives neither a relation in $t$ alone nor a degree or complexity bound. At a parameter where the polynomial condition fails, there is a neighbourhood of the corresponding $(m,Z,0)$ and a constant $\varepsilon>0$ such that $\max_a\|d_qF(Q_a,M,\alpha_0+h)\|\ge\varepsilon|h|$ there for $h\ne0$. Otherwise a sequence in shrinking neighbourhoods would satisfy \eqref{eq:simultaneous}.

\section{Varying the first derivative of the masses}\label{sec:varying}

We return to exact solutions and prescribe the mass derivative separately for each target. Fix $m\in\R_{>0}^N$ and rational $\alpha_0>0$. A pair $(q,v)$ is \emph{attainable} if $q$ is a limit in \eqref{eq:limits} for the derivative $v$, normalized by $c_m=0$ and $I_m=1$. We also call $(v,x(q))$ attainable. The mass derivatives of the scale-invariant function $F$ are
\[
  J_i(q)=\partial_{m_i}F(q,m,\alpha_0),\qquad J=(J_1,\ldots,J_N).
\]
Here we hold the positions fixed and differentiate in the ambient positive mass cone. These derivatives depend only on shape. On the fixed normalization they have the simple form
\begin{equation}\label{eq:mass}
  J_i(q)=\sum_{j\ne i}m_j r_{ij}^{-\alpha_0}
    +\frac{\alpha_0}{2}U_{\alpha_0,m}(q)|q_i|^2.
\end{equation}
In fact $\partial_{m_i}I_m=|q_i-c_m|^2$, since the term arising from the derivative of $c_m$ vanishes by centring.

In the centred frame,
\[
 |q_i|^2=\frac{1}{m_{\rm tot}}\left(\sum_jm_jr_{ij}^2-I_m\right).
\]
Thus $J$ is a semialgebraic function of the normalized distances. The following identity is independent of any constraint on $(v,J)$.

\begin{lemma}[Differential identity for attainable pairs]\label{lem:attainable-form}
Set $p=-\alpha_0$, $w_{ij}=m_i m_j$ and $\ell_e=\log x_e$. Consider either a definable germ of attainable pairs $(v,x)$ or a definable $C^1$ patch of such pairs. Include $x^p,\ell,J$ as coordinates, and in the patch case restrict to a nonempty relatively open subpatch with minimal closure as in Lemma~\ref{lem:patch}. In the function field of the complex Zariski closure $Y$ of $(v,x,x^p,\ell,J)$ one has
\begin{equation}\label{eq:varying}
  \sum_i v_i\,dJ_i
   =\sum_e w_e x_e^p(1+p\ell_e)\,d\log x_e .
\end{equation}
The position differential is taken with $v$ fixed before lifting to $Y$. This gives $\sum_i v_i\,dJ_i$ even when $v$ varies along the lifted patch. No $J_i\,dv_i$ term occurs.
\end{lemma}

\begin{proof}
Lift to normalized positions $q$ by definable choice. The graph of $h\zeta_j=\partial_j f$ used in Section~\ref{sec:limits} depends only on $f=F(\,\cdot\,,m,\alpha_0)$, hence is common to all $v$. At each target apply \eqref{eq:gradient} with its own $v$. The positive root lift of the target, with $h=0$ and
\[
 \zeta=-\nabla_q\bigl(G_0(q)+J(q)\cdot v\bigr)
     \quad\text{computed with }v\text{ fixed},
\]
lies in the closure of that graph. All these coordinates are definable in the target variables. No choice of a common sequence of approximations is needed.

Let $\widetilde Y$ be the closure of the full lift. For a germ it is irreducible. For a patch first shrink to a $C^1$ lift and then use Lemma~\ref{lem:patch}. The projection $\widetilde Y\to Y$ is dominant because the base closure does not shrink. The projection to the auxiliary coordinates is dominant onto its image closure $W$, an irreducible subvariety of the special fibre in one component of the graph closure. All closures involving roots are taken in the open sets where those roots are nonzero. Lemma~\ref{lem:specialization} on $W$ gives $\sum_j\zeta_j\,dq_j=0$. Pull this identity back to $\C(\widetilde Y)$. The computation following \eqref{eq:limit-form} gives the right side of \eqref{eq:varying} from $-\nabla_qG_0$, and the other term is $-\sum_i v_i\,dJ_i$. No $J_i\,dv_i$ appears because the partial derivatives were taken at fixed $v$. Both sides are defined over $\C(Y)$ and the map on differentials is injective, which proves the identity there.
\end{proof}

\begin{theorem}\label{thm:attainable}
Let $S\subset\R^N\times\R^N$ be a semialgebraic set which is a finite union of smooth semialgebraic manifolds on each of which the two-form
\[
  \sum_i dv_i\wedge dJ_i
\]
vanishes. Then the attainable pairs with $(v,J(q))\in S$ give only finitely many shapes.
\end{theorem}

For example one may hold $v$ fixed or hold $J$ fixed. One may also prescribe $v=\nabla P(J)$ for a polynomial $P$, or impose any semialgebraic curve of relations between the two vectors. In particular the set of attainable pairs $(v,x)$, with $x$ the list of normalized distances, contains no semialgebraic arc with $x$ varying.

\begin{proof}
If infinitely many shapes occur, definable choice gives a germ $(q,v)$ with varying distance tuple, with $(v,J(q))$ in one smooth piece of $S$. Apply Lemma~\ref{lem:attainable-form}. At general points of the selected germ, Lemma~\ref{lem:graph} for projection to $(v,J)$ puts the projected algebraic tangent space in the tangent space of that piece. Thus $\sum_i dv_i\wedge dJ_i$ vanishes over the function field, and the left side of \eqref{eq:varying} is closed. This is where semialgebraicity of the piece enters. Vanishing on the one-dimensional path alone would give no such information. Exterior differentiation of \eqref{eq:varying} followed by the argument after \eqref{eq:log} gives $\dot x_e=0$ for every $e$, a contradiction.

For the assertion about an arc, a semialgebraic arc in the normalized distance and $v$ coordinates has semialgebraic image of dimension at most one in the $(v,J)$ coordinates by \eqref{eq:mass} and the centred formula for $|q_i|^2$. On every smooth piece of that image the two-form vanishes.
\end{proof}

\begin{corollary}\label{cor:projection}
Let $L\subset\R^N$ be a linear space. Allow all first derivatives $v\in v_0+L$. Among the attainable shapes there are only finitely many with any given orthogonal projection of $J$ onto $L$. The dimension of the attainable set of distance tuples equals the dimension of its image under this projection of $J$.
\end{corollary}

\begin{proof}
For a fixed projected value the allowed pairs lie in a translate of $L\times L^\perp$, on which the two-form vanishes. Apply Theorem~\ref{thm:attainable}. The projection of $J$ is a definable function of the distance tuple with finite fibres, so the dimension formula gives equality.
\end{proof}

The restriction to attainable shapes is important. Even if the mass derivatives in \eqref{eq:mass} were constant on a component of the Newtonian critical set, the corollary would control only the shapes on that component which occur as limits in \eqref{eq:limits}.

\section[Local products of Zariski closures]{Local product structure of the Zariski closure of attainable pairs}\label{sec:product}

The condition on a semialgebraic arc in Section~\ref{sec:varying} admits a quantitative version. Let $x$ denote the list of normalized distances. Write $\operatorname{Zcl}_{\C}$, or an overline, for complex Zariski closure. Consider the set of attainable pairs $(v,x)$. Its projection to $v$ has finite fibres by Theorem~\ref{thm:limits}.

\begin{theorem}\label{thm:independence}
Let $V$ be a smooth semialgebraic manifold of mass derivatives, of dimension $n$. Suppose a choice $v\mapsto x(v)$ of attainable tuples is definable on a nonempty open subset of $V$. On a smaller nonempty open subset $V_0$ one has
\begin{equation}\label{eq:product}
\operatorname{Zcl}_{\C}\{(v,x(v)):v\in V_0\}
  =\operatorname{Zcl}_{\C}(V_0)\times\operatorname{Zcl}_{\C}(x(V_0)).
\end{equation}
Each point of a dense open subset of the branch domain in $V$ has a neighbourhood on which this equality holds.
\end{theorem}

The equality rules out extra mixed polynomial relations locally. The two lists can each satisfy their own polynomial relations, and the equality makes no assertion that the real set of attainable pairs is a Cartesian product.

In particular, when a single real parameter ranges over an interval of an affine line of first derivatives, a varying coordinate of an attainable branch cannot be an algebraic function of that parameter on any open subinterval where it has nonzero derivative.

\begin{proof}[Proof of Theorem~\ref{thm:independence}]
Pass to an open cell on which the choice is $C^1$ and its differential has constant rank $k$. In addition to $v$ and $x$, include $x^p$, $\ell=\log x$ and $J$ as in the preceding section, all on the positive branch. Shrink to a domain $V_0$ with minimal closure $Y$ by Lemma~\ref{lem:patch}. By Lemma~\ref{lem:attainable-form}, \eqref{eq:varying} holds in $\C(Y)$ without imposing any condition on the two-form in the $(v,J)$ coordinates. Its exterior derivative is
\begin{equation}\label{eq:two-form}
  \sum_i dv_i\wedge dJ_i=p\sum_e w_e x_e^p\theta_e\wedge d\log x_e,
  \qquad \theta_e=d\ell_e-d\log x_e.
\end{equation}
Use $\mathcal T,T_0,K_0$ as in Lemma~\ref{lem:logrank} and give the distance coordinates the inner product with weights $w_e x_e^p$. For $a\in K_0$ one has $dJ(a)=0$ by \eqref{eq:mass}, since the squared norms of the normalized positions are functions of the distances and the rational powers are regular on the branch. Contracting \eqref{eq:two-form} with $a$ gives
\[
  dv(a)\cdot dJ(\,\cdot\,)
  =p\,\langle d\ell(a),d\log x(\,\cdot\,)\rangle .
\]
By the lemma, the map $w\mapsto w\cdot dJ$ on $dv(K_0)$ has rank at least $k$. Its kernel contains $dv(K_0\cap T_0)$, since $d\ell=d\log x$ on actual tangents. This last space has dimension $n-k$, since $v$ parametrizes the patch. We obtain $\dim dv(K_0)\ge n$.

The dimension of $\overline{V_0}$ equals $n$, since $V_0$ is contained in $V$ and contains a relatively open semialgebraic neighbourhood in $V$. In characteristic zero the generic differential rank of an algebraic projection equals the dimension of its image closure, by extending a transcendence basis. Thus $\dim dv(K_0)\le n$ as well. Since $K_0=\ker dx$, the rank formula with $e_0=\dim\overline{x(V_0)}$ gives
\[
  \dim\overline{(v,x)(V_0)}=e_0+\dim dv(K_0)\ge e_0+n .
\]
The two factor closures in \eqref{eq:product} are irreducible, of dimensions $n$ and $e_0$ respectively. Their product is irreducible of dimension $n+e_0$, proving equality. The argument starts on any nonempty open part of the branch domain. The union of the resulting open sets is therefore dense in that domain.
\end{proof}

\section{Directions tangent to the mass strata}\label{sec:strata}

Fix $N,D$ and a positive rational exponent $\alpha_0$. The central configurations at this exponent form a semialgebraic incidence set with coordinates $(q,m)$. Use the normalization $c_m=0$, $I_m=1$.

\begin{theorem}\label{thm:strata}
There is a finite Nash stratification of the positive mass cone with the following property. Fix $m$ in a stratum $B$ of codimension $c$ and write $L=T_mB$.
\begin{enumerate}
  \item On the entire fibre of normalized central configurations at $m$, the orthogonal projection of $J$ to $L$ takes only finitely many values.
  \item For every $v_0$, all first derivatives in $v_0+L$ together yield only finitely many attainable shapes. When $v$ ranges over all of $\R^N$, the set of attainable distance tuples has dimension at most $c$.
\end{enumerate}
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:projection} to the normalized incidence over the positive mass cone. On a source piece the full differential of $F$ at $\alpha_0$ is $\sum_i J_i\,dm_i$ because the position gradient vanishes. Hence $\sum_i dJ_i\wedge dm_i=0$. Pair this form with a vertical tangent $a$ and a lift of $u\in L$. We get $u\cdot dJ(a)=0$. Thus the projection in (1) is constant on every connected component of a fibre in a source piece. There are only finitely many such components.

Apply Corollary~\ref{cor:projection} to each value in (1). The remaining parameter $v_0$ may be taken in $L^\perp$. The resulting family of finite sets is definable, so its union has dimension at most $\dim L^\perp=c$.
\end{proof}

\subsection*{A consequence at a fixed mass}

In the plane use the slice $q_1=0$, $q_2=(1,0)$ with coordinates $z$ for the remaining points. This fixes direct similarities. Distinct mirror images are counted separately on the slice. Invariance of $F$ makes stationarity there equivalent to the central equations. Its mass derivatives are still given by $J$ after normalization. Write
\[
  H=F_{zz}(z,m,\alpha_0),\qquad B_m=F_{zm}(z,m,\alpha_0).
\]
If $[H\ B_m]$ has full row rank, the implicit function theorem continues this critical point for a varying exponent by varying the positions and masses. Thus the shape is attainable for some $v$. The next restriction uses only Theorem~\ref{thm:strata}(1).

\begin{proposition}\label{prop:codimension}
Let $C$ be a compact connected component of the critical set at fixed masses in the planar slice, of real dimension $k>0$. If $[H\ B_m]$ has full row rank everywhere on $C$, then the mass stratum containing $m$ has codimension at least $k+1$.
\end{proposition}

\begin{proof}
Theorem~\ref{thm:strata}(1) and connectedness imply $J(C)\subset A$ for an affine $c$-plane $A$ parallel to $L^\perp$. Set
\[
 \Psi(z)=\big(F_z(z,m,\alpha_0),J(z)\big),\qquad
 D\Psi(z)=[H\ B_m]^{\mathsf T}.
\]
The derivative formula follows from symmetry of $H$ and equality of mixed partials. Thus $\Psi$ is an immersion on a neighbourhood of $C$. For each $z\in C$ take neighbourhoods $U_z$ of $z$ and $V_z$ of $\Psi(z)$ on which $\Psi$ is a local analytic embedding with
\[
 \Psi(C\cap U_z)\cap V_z
    =\Psi(U_z)\cap(\{0\}\times A)\cap V_z .
\]
Indeed the semialgebraic critical set has finitely many connected components, so $U_z$ may exclude the others. This local comparison gives $k\le c$ and does not assume global injectivity of $J$.

If $k=c$, there is a point where this intersection contains a relatively open neighbourhood in $\{0\}\times A$. Indeed one can use a smooth $k$-dimensional patch of $C$. The set of points of $C$ with this local property is open and also closed in $C$. At a limit point take one embedding chart and shrink its ambient ball about the image point so that the image manifold in that ball is the common zero set of analytic functions. Intersect the ball with $\{0\}\times A$. On this connected relative ball the defining functions vanish on a nonempty open subset by the local property at a nearby point of $C$ in the same chart. They vanish on the whole ball by analytic continuation. Connectedness now gives the property at every point of $C$. Consequently $J(C)$ is open in $A$. It is also nonempty and compact, impossible since $c=k>0$.
\end{proof}

In the planar slice compactness for a fixed positive mass vector follows from the collision argument of Theorem~\ref{thm:limits} with constant parameters, followed by the continuous change of normalization. In particular any positive-dimensional component over a stratum of codimension at most one must contain a point where the full stationarity matrix loses rank. We do not know how to exclude these points or components over higher codimension strata in general.

\subsection*{The mass simplex and common first derivatives}

For the rest of the paper take $m\in\Delta$. Normalizing $m+hv+o(|h|)$ by total mass replaces $v$ by $v-(\sum_i v_i)m\in E$. Although $J$ is the ambient derivative, we pair it only with vectors in $E$ on the simplex. The proof of Theorem~\ref{thm:strata} applies verbatim with base $\Delta$, using the common stratification of Theorem~\ref{thm:simultaneous}. In part (2) the velocities now range over $E$ and the complementary space is $E\cap L^\perp$. Henceforth $c$ denotes codimension in $\Delta$.

For comparison, if a tuple of exact limits has a common finite derivative $v$, the preceding argument already bounds the dimension of that family by $c$. For each coset of $T_mB$ in $E$ all the shapes together form a finite set, as does any fixed Cartesian power of it. The cosets have $c$ parameters. This argument permits separate exponent sequences for the different members.

There is a closer link when the targets are attained with the same $v\in E$ from the same side of $\alpha_0$. For each target $Z$ take the infimum, over $Q$ in a small collision-free neighbourhood of $Z$, of
\[
  \|Q-Z\|+|h|^{-1}\|d_q F(Q,m+hv,\alpha_0+h)\|.
\]
This definable function tends to zero along a sequence on that side, by \eqref{eq:limits} and local boundedness of the mixed derivatives. Monotonicity gives the full one-sided limit zero. Choosing near-minimizers for finitely many targets at common values of $h$ proves \eqref{eq:simultaneous} with $M=m+hv$. The resulting configurations need only satisfy the residual estimate.

\section{Local counts along a central arc}\label{sec:arcs}

Fix $\alpha_0\in\Q_{>0}$, $m$ in a stratum $B$ of $\Delta$ as above, and a Nash arc $q(t)$ of central configurations for $(m,\alpha_0)$ on an open interval $I$. Assume the normalized distance list varies along the arc. We may normalize the positions by $c_m=0$, $I_m=1$. Write
\[
  G_0(q)=\partial_\alpha F(q,m,\alpha_0),\qquad
  g(t)=\frac{d}{dt}G_0(q(t)),\qquad J(t)=J(q(t)).
\]
In this notation $G_0$ is the exponent derivative alone. Put
\[
  \mathcal B=\{t\mapsto J'(t)\cdot w:w\in E\},\qquad
  r=\dim\mathcal B=\dim\operatorname{aff}J(I).
\]
Indeed, $m\cdot J=(2+\alpha_0/2)F$ by homogeneity in the masses, and $F$ is constant on the arc. Thus $m$ annihilates $J'$ and $\R^N=E\oplus\R m$. The span of the derivatives $J'(t)$ is the direction space of the affine hull. By Theorem~\ref{thm:strata}(1) and connectedness, $J'(t)$ annihilates $T_mB$, so $r\le c$.

\begin{proposition}\label{prop:arc}
There is a finite subset of $I$, independent of $v$, such that on each complementary interval and for every fixed $v\in E$ at most $r$ parameters give shapes attainable with derivative $v$. Each target may use its own sequence in \eqref{eq:limits}. No hypothesis on the normal Hessian is needed.
\end{proposition}

\begin{proof}
Except at finitely many $t$, every derivative $v$ attaining $q(t)$ satisfies
\begin{equation}\label{eq:arc}
  g(t)+J'(t)\cdot v=0.
\end{equation}
Indeed, the set of $t$ for which \emph{some} attaining $v\in E$ violates \eqref{eq:arc} is definable. If infinite, it contains an open subinterval on which definable choice gives a germ $v(t)$ of violations. Apply Lemma~\ref{lem:attainable-form} and evaluate \eqref{eq:varying} on the actual derivative with respect to $t$. This gives \eqref{eq:arc}, since on the normalized arc $G_0=-\sum_e w_e x_e^p\log x_e$ with $p=-\alpha_0$. This is a contradiction.

Choose a basis $b_1,\ldots,b_r$ of $\mathcal B$. The analytic functions $b_1,\ldots,b_r,g$ are linearly independent on every open subinterval. Otherwise $G_0-J\cdot w$ would be constant there for some $w\in E$. Apply Theorem~\ref{thm:log} on that interval to $J\cdot w-G_0$, using the Nash functions $x_e(t)$ and $J(t)\cdot w$. It would give a finite distance image, impossible by analyticity and nonconstancy.

For clarity, every initial Wronskian of this ordered list is nonzero off a finite set. For each independent initial list, constant column operations on its Taylor series at an interior point give distinct orders of vanishing. The leading coefficient of the Wronskian is then a nonzero multiple of a Vandermonde determinant. Analyticity and definability give only finitely many zeros. On an interval avoiding these zeros, any nontrivial linear combination of the first $j$ functions has at most $j-1$ zeros, counted with multiplicity. Indeed, for a list $f_1,\ldots,f_j$, divide by $f_1$, differentiate and apply Rolle's theorem inductively, using
\[
 W\big((f_2/f_1)',\ldots,(f_j/f_1)'\big)
   =W(f_1,\ldots,f_j)/f_1^{\,j}.
\]
This proves the assertion by \eqref{eq:arc}. For $r=0$ one simply removes the zeros of $g$.
\end{proof}

\subsection*{Interpolation and bounds for common perturbations}
Use the planar slice of Proposition~\ref{prop:codimension} and a regular Nash arc $z(t)$ of central points as above, with nonconstant normalized distance list. Work on a graph chart $z(t)=(t,y_0(t))$ after a linear coordinate change. The functions $G_0,J$ are unchanged by this choice of representatives. Use a stratification adapted also to the incidence set on this slice. We count points of the slice, keeping mirror images separate.

Assume throughout the next two propositions that $\ker F_{zz}(z(t),m,\alpha_0)=\R z'(t)$ along the arc. The first conclusion holds for every $r\le c$.

\begin{proposition}[Interpolation]\label{prop:interpolation}
After deleting finitely many parameters, choose any $r$ distinct nodes $t_i$ in one remaining interval. There is a common analytic curve $M(h)=m+O(h)$ in $\Delta$ and, for all sufficiently small $h$, a critical point of $F(\,\cdot\,,M(h),\alpha_0+h)$ near each $z(t_i)$ with tangential coordinate exactly $t_i$. The normal coordinates may move. The range of $h$ may depend on the nodes.
\end{proposition}

\begin{proof}
The Hessian restricted to the $y$ coordinates is invertible, since they complement its kernel. Solve $F_y=0$ uniquely near the arc as $y=Y(t,M,h)$ and write
\[
  P(t,M,h)=F\big((t,Y(t,M,h)),M,\alpha_0+h\big).
\]
The remaining equation is $P_t=0$. These analytic reductions agree by local uniqueness and can be used uniformly on compact subintervals. At $(M,h)=(m,0)$,
\[
  P_t=0,\qquad D_M P_t[w]=J'(t)\cdot w,\qquad P_{th}=g(t).
\]
Choose $w_i\in E$ so that $b_i=J'\cdot w_i$ form a basis of $\mathcal B$ and use the Wronskian subdivision in the proof of Proposition~\ref{prop:arc}. If $r>0$, the matrix $(b_i(t_j))_{j,i=1}^r$ is invertible. Otherwise a nonzero combination of the first $r$ functions would have $r$ distinct zeros on the interval. This matrix is the derivative with respect to $a$ of
\[
 \bigl(P_t(t_j,m+\textstyle\sum_i a_i w_i,h)\bigr)_{j=1}^r
 \quad\text{at }(a,h)=(0,0).
\]
The analytic implicit function theorem supplies $a(h)=O(h)$. The resulting masses have sum one and remain positive. For $r=0$ there are no nodes to prescribe.
\end{proof}

\begin{proposition}[Upper bounds]\label{prop:saturated}
Suppose in addition that $r=c$. After a further finite subdivision, let $K$ be a compact subinterval of any remaining open piece. There is a fixed tubular neighbourhood over $K$ and an $\varepsilon>0$ such that, for $M\in\Delta$ with $\|M-m\|<\varepsilon$ and $0<|h|<\varepsilon$, the function $F(\,\cdot\,,M,\alpha_0+h)$ has at most $r$ critical points in that neighbourhood with $t\in K$.

Let $Z_1,\ldots,Z_s$ be the normalized planar representatives of distinct nodes of one open piece. Suppose that planar configurations $Q_{i,n}$ satisfy \eqref{eq:simultaneous} along one sequence $(M_n,h_n)$, with $Q_{i,n}\to Z_i$ for every $i$ along the full sequence. Then $s\le r$. No rate of convergence of $M_n$ to $m$ is required. The bound concerns simultaneous limits in this planar slice. Taking limits along different subsequences would change the hypothesis.
\end{proposition}

\begin{proof}
Use the normal critical graph and $P$ from the interpolation proof. After deleting finitely many parameters, each open arc piece at $m$ lies in one incidence piece over $B$. On this piece the map to $(t,M)\in\R\times B$ is a submersion along the piece. Indeed, the mass projection is a submersion, and the tangent to the original arc is vertical with $dt=1$. Its image therefore contains a neighbourhood of each $(t,m)$ in $\R\times B$. By uniqueness of $Y$, this gives $P_t(t,M,0)=0$ for $M\in B$ locally, uniformly over $K$ by compactness.

Choose analytic coordinates $(a,\xi)$ on $\Delta$ centred at $m$ in which $B$ is $a=0$ and $a\in\R^r$. Integration along line segments in parameter space gives
\begin{equation}\label{eq:factorarc}
  P_t=\sum_{i=1}^r a_i B_i(t,a,\xi)+h\,G_1(t,a,\xi,h).
\end{equation}
The functions $B_i(t,0,0)$ form a basis of $\mathcal B$, since $T_mB$ is precisely the kernel of $w\mapsto J'\cdot w$ in $E$ by $r=c$. Also $G_1(t,0,0,0)=g(t)$. Use the Wronskian subdivision in the preceding proof with this basis. On $K$ all initial Wronskians stay nonzero for small parameters by continuity. Since $h\ne0$, \eqref{eq:factorarc} has at most $r$ zeros there.

For the second assertion, suppose $r+1$ distinct limiting nodes exist, and choose $K$ containing them in its interior. In the slice coordinates the residuals $F_y,F_t$ are $o(|h|)$ by smoothness of the local choice of representatives. This applies also to \eqref{eq:simultaneous} after taking representatives converging to the specified slice points. Similarities with bounded scale and inverse scale preserve the residual order. The local inverse of $y\mapsto F_y(t,y,M,\alpha_0+h)$ has uniformly bounded derivative near each node. Hence
\[
 |y-Y(t,M,h)|\le C\|F_y(t,y,M,\alpha_0+h)\|=o(|h|).
\]
The bounded mixed derivatives show that $P_t=o(|h|)$ at the current $t$ on the graph. Divide \eqref{eq:factorarc} by $\rho=(|a|^2+h^2)^{1/2}$ and take one subsequence with $(a,h)/\rho\to(u,\lambda)$ of norm one. The error tends to zero because $\rho\ge|h|$. At all $r+1$ nodes we obtain
\[
 \sum_{i=1}^r u_i B_i(t,0,0)+\lambda g(t)=0,
\]
contradicting the zero count for this list. For $r=0$ the subdivision removes the zeros of $g$ and the same argument applies with $\lambda=\pm1$. This bound concerns distinct limits. It places no bound on the number of approximate points near a single node.
\end{proof}

\subsection*{The coefficient ideal}
Continue to assume $r=c$ and use the coordinates in \eqref{eq:factorarc}. At $h=0$ the $r$ node equations locally determine precisely $a=0$ for every small $\xi$. Hence on their common zero set the reduced equation vanishes identically in $t$. Equivalently, the remainder after solving the node equations vanishes to every order in the remaining mass parameters. One can also read off the coefficient ideal of $P_t(t,M,0)$ expanded at any interior $t_0$ of the piece. It is contained in $(a_1,\ldots,a_r)$ by \eqref{eq:factorarc}. The first $r$ Taylor coefficients are an analytic matrix times $a$, with invertible matrix at the origin by the Wronskian condition. Thus the ideal equals $(a_1,\ldots,a_r)$ and has $r$ minimal generators. When $r=0$ it is the zero ideal.

\appendix
\section{Normalization and residual estimates}\label{sec:residuals}

\subsection*{The planar slice with multiplier one}

For the Newtonian problem it is convenient to fix the multiplier instead of the inertia. For $\alpha=1+h>0$ write
\[
  \Phi(q,M,\alpha)
   =\frac{1}{\alpha}U_{\alpha,M}(q)+\frac12\sum_i M_i|q_i|^2 .
\]
In the plane impose $(q_2-q_1)_2=0$, $(q_2-q_1)_1>0$. The rotation direction is transverse to this slice, and the differential of $\Phi$ kills that direction. Hence full and restricted gradient norms are comparable locally, uniformly on compact subsets away from collisions. Critical points have centre of mass zero and multiplier one in \eqref{eq:central}.

Here is the precise relation to \eqref{eq:simultaneous}. For general positions $q$ let $I=I_M(q)$, $\rho=F(q,M,\alpha)^{1/(\alpha+2)}$ and
\[
  z_i=\rho\,\frac{q_i-c_M(q)}{\sqrt I}.
\]
Then $I_M(z)=U_{\alpha,M}(z)=\rho^2$. Direct differentiation at this centred representative gives
\[
  \nabla_q F(z,M,\alpha)=\alpha\rho^\alpha\nabla_q\Phi(z,M,\alpha),
  \qquad
  \nabla_q F(z,M,\alpha)=\frac{\sqrt I}{\rho}\nabla_q F(q,M,\alpha).
\]
The second identity follows by applying a fixed translation and dilation to the gradient of a similarity-invariant function. Thus an $o(|h|)$ residual for $F$ yields one for $\Phi$ after rescaling and rotation. Conversely, if the full $\Phi$ residual at $z$ is $o(|h|)$ near a collision-free limit, summing the gradient blocks and pairing them with $z_i-c_M(z)$ gives
\[
 c_M(z)=o(|h|),\qquad I_M(z)-U_{\alpha,M}(z)=o(|h|).
\]
The gradient formula for $F$ then gives $\nabla_q F(z,M,\alpha) =o(|h|)$. Normalizing the limiting positions with the fixed mass $m$ changes this estimate only by bounded factors. One may keep the two mirror images distinct on the slice. The dimension bound is unchanged. There are at most $2^s$ choices for an ordered $s$-tuple, hence at most $2^N$ in the sample estimates, where $s\le N$. Increase the sample constant by this factor if mirror images are counted separately.

For a normalized Newtonian configuration $x$ put $U=U_{1,m}(x)$ and $\rho=U^{1/3}$. The mass and exponent derivatives at fixed positions satisfy
\[
 \partial_m\Phi(\rho x,m,1)=\rho^{-1}J(x),\qquad
 \partial_\alpha\Phi(\rho x,m,1)
   =\rho^{-1}G_0(x)-\rho^2(1+\log\rho).
\]
Since $U$ is constant along a connected normalized Newtonian arc, the two terms in the tangential equation \eqref{eq:arc} acquire the same constant factor. In particular $r$ is the same in either normalization.

The Hessian condition in Section~\ref{sec:arcs} also has the same meaning on the two planar slices. Fix $M\in\Delta$ and $\alpha>0$. Write $q_i=a+u x_i$ with $a=c_M(q)$ and $u=\sqrt{I_M(q)}$, so $c_M(x)=0$ and $I_M(x)=1$. Then
\[
  \Phi(q,M,\alpha)=\tfrac12(|a|^2+u^2)
      +\frac{u^{-\alpha}}{\alpha}F(x,M,\alpha).
\]
The critical equations in $(a,u)$ give $a=0$ and $u=\rho=F(x,M,\alpha)^{1/(\alpha+2)}$. The corresponding Hessian block is $\diag(1,1,\alpha+2)$. Its Schur complement is the Hessian of the reduced function $(1/\alpha+1/2)F(x,M,\alpha)^{2/(\alpha+2)}$. At a critical point this equals $\rho^{-\alpha}/\alpha$ times the shape Hessian of $F$. Thus projection to the shape coordinates identifies the two kernels. The coordinate $t$ fixed in Proposition~\ref{prop:interpolation} refers to the chosen graph chart.

\subsection*{Separated targets}

We record a quantitative version of Corollary~\ref{cor:samples}. Fix $m,\alpha_0,D$ as in Section~\ref{sec:simultaneous}, let $s=c+1$, and fix a compact semialgebraic set $K$ of collision-free normalized configurations. Use the Euclidean distance between the lists $x(Z)$ to measure separation of shapes. Here $C_N$ is the sample constant in Corollary~\ref{cor:samples}.

\begin{proposition}\label{prop:separation}
There are $a>0$ and an integer $P\ge1$, depending on the fixed data and $K$, with the following property. From any set of more than $C_N$ central shapes represented in $K$ and separated pairwise by at least $\delta$, $0<\delta\le1$, one can select $j\le s$ distinct targets with representatives $Z_1,\ldots,Z_j$ such that
\[
 \begin{gathered}
   0<|h|\le a\delta^P,\qquad M\in\Delta,\qquad
   \|M-m\|\le a\delta^P,\qquad
   \max_{i\le j}\|Q_i-Z_i\|\le a\delta^P\\
   \Longrightarrow\qquad
   \max_{i\le j}\|d_qF(Q_i,M,\alpha_0+h)\|
         \ge a\delta^P |h| .
 \end{gathered}
\]
\end{proposition}

\begin{proof}
Take a compact semialgebraic neighbourhood of $K$ avoiding collisions, a compact semialgebraic neighbourhood of $m$ in $\Delta$, and $0<|h|\le\alpha_0/2$. For $Z\in K^s$ let $R(Z)$ be the infimum over $Q_i,M,h$ in these ranges of
\[
 \max\left\{|h|,\ \|M-m\|,\ \max_i\|Q_i-Z_i\|,\
      |h|^{-1}\max_i\|d_qF(Q_i,M,\alpha_0+h)\|\right\}.
\]
Only the distance to the targets varies with $Z$ in this maximum. It is uniformly Lipschitz, so its infimum over the fixed domain is Lipschitz as well. By \eqref{eq:simultaneous}, $R(Z)=0$ precisely for simultaneous limits. We now work in the polynomially bounded structure $\R_{\mathrm{an}}$ of restricted analytic functions \cite{DD88,Dri98,DM96}. For the identification with globally subanalytic sets and the growth property see also~\cite[pp.~7 and~9]{Edm00}. All distances and inertias stay in compact subintervals of $(0,\infty)$. Hence the logarithms and exponentials in the gradient are restricted to compact intervals. The factor $1/|h|$ is semialgebraic on the punctured domain. Thus $R$ is definable in $\R_{\mathrm{an}}$.

Take $C_N+1$ central representatives in $K$ with the prescribed separation. Over all ordered $s$-tuples from them, repetitions allowed, the maximum of $R$ is positive by Corollary~\ref{cor:samples}. Minimize this maximum over all such samples. The centrality constraints at rational $\alpha_0$ are semialgebraic and closed on $K$, so the minimum is positive by compactness and continuity. Use the value one when there is no such sample. This positive function of $\delta$ is definable in $\R_{\mathrm{an}}$. Polynomial boundedness applied to its reciprocal at $\delta=1/t$ gives a lower bound $2a\delta^P$ near zero. For the remaining values of $\delta$, use nestedness of the nonempty sample spaces and decrease $a$ if needed. Choose a tuple attaining the maximum for the given sample, so that $R(Z)\ge 2a\delta^P$. Decrease $a$ to stay inside the chosen neighbourhoods. When the first three entries of the maximum defining $R$ are at most $a\delta^P$, its fourth entry must be at least $2a\delta^P$. This implies the asserted inequality. Repeated entries can be removed by using the same $Q_i$ at each occurrence. The constants $a,P$ depend on the fixed data and $K$, whereas $C_N$ depends only on $N$.
\end{proof}

For the planar multiplier-one slice take $\alpha_0=1$, use Newtonian critical representatives as targets in a compact semialgebraic subset of the collision-free slice, and replace $C_N$ throughout Proposition~\ref{prop:separation} and its proof by $2^N C_N$. Measure separation in slice coordinates, since distinct mirror images have identical distance lists. Use the restricted gradient of $\Phi$ as residual. The normalization above identifies limiting tuples up to the finite mirror choices, and the infimum remains definable in $\R_{\mathrm{an}}$ on compact semialgebraic neighbourhoods. An arbitrary compact subset of this open slice is contained in such a neighbourhood by a finite covering by closed balls.

\section*{Acknowledgements}
\begin{sloppypar}
The first named author is partially supported by the National Key Research and Development Program of China (NKPs) [Grant Number 2024YFA1013201], the Natural Science Foundation of Chongqing (NSFCQ) [Grant Number \mbox{CSTB2024NSCQ-LZX0040}], and the Special Project of Chongqing Municipal Science and Technology Bureau [Grant Number 2025CCZ015].
\end{sloppypar}

\section*{Declaration of AI use}
This manuscript was prepared and revised with the assistance of OpenAI's Codex, including help with proof analysis, mathematical exposition, notation, reference checking, and typesetting. The authors take full responsibility for the content.

\urlstyle{same}

\end{document}